\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,bm,booktabs}
\usepackage[margin=1.08in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{14,65,93}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\bfseries Exact entanglement distillation with separated helpers\\[4pt]
\large Success and failure exponents, crossing cuts and Gaussian fluctuations}
\author{Ruiqing Yan \qquad Ting Gan\\[3pt]
\small School of Computer Science, Wuhan University}
\hypersetup{pdfauthor={Ruiqing Yan and Ting Gan},
pdftitle={Exact entanglement distillation with separated helpers: Success and failure exponents, crossing cuts and Gaussian fluctuations}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two terminals seek to distill a maximally entangled state of prescribed
rank from many copies of a pure state. The other parties can help by
local operations and classical communication (LOCC). Each helper can
act jointly on its own copies, but the helpers cannot pool their systems.

For any fixed number of helpers and fixed local dimensions, we determine
the optimal exponents at prescribed asymptotic rates. Below the minimum
cut entropy, one cut determines the failure exponent. Above it, the success exponent
is the largest cost of a nested chain of cuts. We express this cost
through matrix scalings on a single copy and give a four-qubit state
for which dropping any cut from the maximizing chain changes the answer.
We give local protocols for both regimes and prove matching bounds
for the larger class of separable operations.

At fixed success probability, the second-order term is a quantile of
the minimum of correlated Gaussian variables, one for each minimizing
cut. The remainder in log rank is at most logarithmic in the block length and
bounded when the minimizing cut is unique. The proof uses
inclusion--exclusion over chains to handle projections on crossing
cuts that need not commute.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{2em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}
Suppose a repeater shares an entangled pair with each of two
terminals. The terminals ask for a maximally entangled pair of rank
$M$. If the repeater first concentrates the two links separately and
then swaps entanglement, both links must supply rank $M$. Either link
alone can cause failure. Can a joint operation at the repeater change
the exponential cost of meeting the request?

For a general pure state there need not be an underlying pair of
links. There is still a bipartite test for every cut separating the
terminals. With two helpers $C,D$, for example, one can group $A$
with $C$ or with $D$. The two tests can involve incompatible
projections, and the parties on one side of a cut cannot in general
act jointly. This makes it unclear how much information the tests
retain about a protocol with separate helpers.

For the two independent links, separate concentration followed by
swapping attains both optimal exponents. Failure on either link
suffices, so the smaller failure exponent governs the pair
(Theorem~\ref{reliability}). Success requires both links, so their
success exponents add (Section~\ref{composition}).
For general pure states a single cut still determines the exponent
of rare failure. Predicting
exponentially rare success can require a whole chain of cuts.
When neither probability is small, even cuts that cross can contribute
to the same fluctuation.

\paragraph{Operational setting.}

Let $x$ be a known unit pure state shared by terminals $A,B$ and
$h$ helpers. Each party may act on all its own copies and exchange
classical messages. Only the extension in Appendix~\ref{catalysis} allows borrowed entanglement. On success the
terminals must share exactly a maximally entangled state of prescribed
Schmidt rank $M$. All logarithms are binary unless indicated otherwise.
Write $p_n(M)$ for optimal success on $n$ copies, understood as a
supremum. We allow sublinear losses in $\log M$ for asymptotic
rate statements. A zero success exponent permits a probability
that tends to zero subexponentially. The default operation class is local operations and classical
communication (LOCC). A superscript SEP allows separable instruments,
whose branches admit product Kraus decompositions. For an instrument sequence let $q_n$ denote its actual
success probability and require $\liminf_n(\log M_n)/n\ge s$.
We maximize $\liminf_n -\log(1-q_n)/n$ on the direct side and minimize
$\limsup_n -\log q_n/n$ on the strong-converse side, with
$-\log 0=+\infty$. Deterministic conversion requires $q_n=1$
at every length. For $0\le r<\infty$, let $R^*(r)$ be the largest rate
with success exponent at most $r$. We define $R^*(\infty)$ by taking
the supremum over finite budgets.

\paragraph{Why the rate convention matters.} The distinction between rank and rate affects even a single link.
A binary link of spectrum $(3/4,1/4)$ has success
$2^{-n}$ at rank $2^n$ by Vidal's formula. At closed rate one
the exponent is only $\log(2/\sqrt3)$ by the uniform type
(or its nearest available type) and the single-cut converse.

\subsection{Results and proof structure}
Every separating cut has one side $AS$, where $S$ is a subset of
the helpers. Let $\rho_S$ be its reduced state and
$H=\min_S H(\rho_S)$.
\paragraph{Below the threshold.}
For a required positive failure exponent $r$,
the largest rate is
\[
 \min_S\ \min_{D(Q\Vert P_S)\le r}\sum_i Q_i\log(1/P_{S,i}),
\]
where $P_S$ lists the positive eigenvalues of $\rho_S$.
The minimizing cut can depend on $r$. To attain the bound, the
helpers measure one at a time. We track the spectral tail on each
remaining cut after each outcome, so no group of parties has to
implement a cut projection (Theorem~\ref{reliability}).

\paragraph{Above the threshold.}

For a target rate $s$ up to the smaller terminal log dimension,
the optimal success exponent is
\[
 E_x(s)=2\max_{\mathcal C}\sup_{T_i>0}
 \left\{\sum_{i=0}^h\min_{H(q)\ge s}
 \sum_j q_j\log\sigma_j(T_i)-\log\|T_h\cdots T_0 x\|\right\}.
\]
Here $\mathcal C$ orders the helpers, $T_i$ acts on $A$ and the
first $i$ helpers, and the $\sigma_j$ are singular values.
The order specifies a chain of cuts in the optimization. The helpers can measure independently
without knowing which order maximizes it. The common starting point is
a finite-block comparison with a single subspace of the input tensor
power (Theorem~\ref{a1:block}). Theorem~\ref{a1:chain} eliminates
the block length.

\paragraph{At the threshold.}

When the required success is a fixed $\gamma\in(0,1)$, write
$a_S=(-\log\rho_S-H)x$ on minimizing cuts, with the logarithm taken
on the support. Let $g$ be standard Gaussian on the realification
of the input space and $Y=\min_S\Re\langle g,a_S\rangle$ over those cuts.
Sections~\ref{a3:section} and~\ref{a4:section} prove
\[
 \log M_n^*(\gamma)=nH+\sqrt n\sup\{b:\Pr(Y\ge b)\ge\gamma\}
 +O(\log(n+1)).
\]
The same Gaussian vector $g$ enters every cut. In particular, two
cuts with identical fluctuation vectors contribute only once to the
minimum, however different their underlying subsystems. Theorem~\ref{a4:rank} follows directly from
the finite-block comparison and two estimates on chains. It does
not require the single-copy formula. A unique minimizing cut gives
a bounded remainder (Theorem~\ref{bounded}).

\paragraph{From fixed probabilities to exponents.}
Theorem~\ref{a4:moderate} connects these regimes. The largest squared
length of the vectors $a_S$ controls moderate deviations below $H$.
Above $H$ the relevant quantity is the squared distance from zero to
their convex hull. If that distance vanishes, even a single successful
branch of a separable instrument cannot exceed log rank $nH$.

\subsection{Previous work}
Earlier work on assisted distillation and state merging
\cite{svw,how} established the role of cut entropies in multipartite
protocols. Here we require exact output on every successful branch.
We use the deterministic majorization criterion \cite{nielsen} and
the optimal stochastic conversion rule \cite{vidal} after the helpers
measure. The distinction between success and failure exponents
is already essential in the bipartite case.

Hayashi, Koashi, Matsumoto, Morikoshi and Winter (2002,
\cite{hayashi}, Theorems~6 and~10 and Corollary~7)
treat both bipartite regimes. Vrana (2025,
\cite{vrana}, Theorems~4.3 and~5.17)
gives the exact tripartite tradeoff for all nonnegative exponent budgets.
Section~6 of \cite{vrana} states the multipartite deterministic
rate and sketches its proof. It leaves open the multipartite
strong-converse tradeoff and identifies an obstacle to exponentially
small failure:
truncating the spectrum of a group of parties is generally nonlocal. With two helpers the
cuts $AC$ and $AD$ already cross. Grouping the helpers changes the
operations and loses both constraints. Colomer and Winter (2023,
\cite{cw}, Theorem~6.9
and Corollary~6.10) give one-shot achievability and the asymptotic
minimum entropy rate for multiparty assistance. A zero exponent budget
allows even success tending to zero subexponentially.

The general asymptotic spectrum theorem of Jensen and Vrana
\cite[Theorem~2.16]{jv} characterizes the tradeoff implicitly.
Here the target is a maximally entangled pair, and the optimization
in Theorem~\ref{a1:chain} uses only matrices on one copy.
Bug\'ar and Vrana (2022,
\cite{bv},
Example~4.10 and Remark~5.7) discuss geometric means and the dependence
of upper functionals on their choice. For individual tensor legs, Bug\'ar and Vrana
\cite[Theorems~3.13 and~4.6]{bvs} give a regularized measurement
formula and single-copy equality for free support. Yan and Gan
\cite[Theorem~7.1]{yg} prove single-copy equality for arbitrary
nonzero complex tensors. With several helpers, a chain can also
contain cuts with composite systems on both sides. Vrana and Zuiddam (2026,
\cite{vz},
Theorem~6.8) establish spectrality for non-crossing upper quantum
functionals. Botero et al.\ (2026,
\cite{botero}, Appendix~D)
exhibit an obstruction for ordered products at crossing cuts.
We evaluate the commuting Schur moment of Bug\'ar and Vrana at
positive prices by tree factorization. Optimizing over paths
suffices for the distillation task even though the full set of
separating cuts crosses.

Datta and Leditzky (2014,
\cite{dl}, Theorems~5.15--5.16)
derive one-shot bounds and bipartite second-order concentration under an approximation
criterion. For random tensor networks, Cheng et al.\ (2022,
\cite{cheng}, Theorem~4.12) derive a limiting spectral law given by
the minimum of two independent variables associated with
nonintersecting minimal cuts. Under additional assumptions,
their Corollary~4.14 gives an entropy estimate with logarithmic error. The distinction here
is an exact operational yield with potentially correlated active cuts.
For networks, Perseguers et al.\ (2007,
\cite{per}, Appendix~B)
analyze repeater chains, and Yang, Yang and Luo (2021,
\cite{yang}, Theorem~2)
prove a flow equality for assigned capacities. In Theorem~\ref{a8:flow} the edge capacities are random outputs
of quantum instruments. The converse permits joint operations at
each vertex.

\section{Joint Schur tails and the cost of exact distillation}\label{a1:core}

Let $x$ be a known unit vector in a tensor product $V$ of finite-dimensional
systems $A,B$ and a set $J$ of $h$ separate helpers. All dimensions and
$h$ are fixed. Write $d_A,d_B$ for the terminal dimensions,
$D=\log\min(d_A,d_B)$ and $m=\dim V$. Logs are binary.
On $x^{\otimes n}$, grouped by party, let $p_n(M)$ and $p_n^{\rm SEP}(M)$
be the supremal probabilities of heralding exactly
$\Phi_M=M^{-1/2}\sum_{i=1}^M |ii\rangle$ on the terminals by LOCC and
separable instruments, respectively. The remaining systems may be discarded.

For $S\subseteq J$ write $AS$ for the side containing $A$ and precisely
the helpers in $S$. On $(AS)^{\otimes n}$ let $U_S(s)$ be the sum of
Schur--Weyl isotypic spaces with $H(\lambda/n)<s$, where $H$ denotes
Shannon entropy. A tilde extends a space by the full complementary system.
Define
\[
 W_n(s)=\sum_{S\subseteq J}\widetilde U_S(s),\qquad
 G_n(s)=W_n(s)^\perp,\qquad
 d_n(s)=\|\Pi_{G_n(s)}x^{\otimes n}\|^2 .
\]
Here $\Pi$ denotes orthogonal projection. The sum in $W_n(s)$ is a
linear span. A vector in $G_n(s)$ must therefore avoid the low-entropy
space of every cut. This definition requires no joint measurement.
Theorem~\ref{a1:block} explains why the squared norm of this projection
has operational meaning. For one helper the two labels on the symmetric input are
equivalently those of $A$ and $B$, since complementary Specht modules
contain a diagonal invariant in their tensor product exactly for equal
labels. This recovers the setting of Vrana (2025, Theorem~5.17,
\cite{vrana}).

\subsection{Finite blocks}

Let $D_n(k)$ be the infimum of $\|x^{\otimes n}-\sum_S z_S\|^2$
subject to $\sum_S\operatorname{rank}_{AS}(z_S)\le k$, using
Schmidt ranks across the indicated cuts. The vectors need not be symmetric.

\begin{theorem}\label{a1:block}
There are polynomials $a,b$ depending only on the dimensions and $h$
such that, with $K=2^{ns}$, $0\le s\le D$,
\[
 (1-k/N)p_n^{\rm SEP}(N)\le D_n(k)\quad(0\le k<N),\qquad
 D_n(\lfloor a(n)K\rfloor)\le d_n(s).
\]
For $1\le M\le K/b(n)$,
\[
 p_n(M)\ge (1-O_h(1/n))d_n(s).
\]
Independent helper basis measurements followed by one-way bipartite
concentration and a success announcement suffice.
\end{theorem}

\begin{proof}
Resolve all local garbage in product bases and refine success into product
Kraus operators $L_j$ with only terminal outputs. Purity gives
$L_jx^{\otimes n}=\alpha_j\Phi_N$. Each cut product maps to a product
on $AB$, hence $L_j\sum_S z_S$ has matrix rank at most $k$.
Projecting off its column space leaves squared norm at least
$|\alpha_j|^2(1-k/N)$ on the target. Sum over $j$ using
$\sum_j L_j^*L_j\le I$ and take the infimum. This includes limits of LOCC
since the finite-dimensional separable Choi cone is closed.

Put $t=n+1$. A common $P=t^p$ with integer $p$ satisfies
\[
 P^{-1}2^{nH(\lambda/n)}\le f^\lambda=\dim[\lambda]\le
 2^{nH(\lambda/n)},\qquad \dim U_S(s)\le P K .
\]
Indeed, for $l$ rows, recording the row of each entry of a standard
tableau gives the multinomial upper bound. The hook formula gives the lower
bound $n!/\prod_i(\lambda_i+l-i)!$, within a polynomial of the multinomial,
itself at least $t^{-l}2^{nH(\lambda/n)}$ by the type bound.
There are at most $t^l$ labels with at most $l$ rows and polynomial
multiplicities by the Weyl dimension formula, with $l$ bounded by $m$.
Decompose $\Pi_{W_n(s)}x^{\otimes n}$ in the defining sum. Each summand
has cut rank at most the dimension of its low space, giving $a=2^hP$.

For the lower bound choose
\[
 e_h=0,\quad e_{i-1}=3e_i+4p+6,\quad L=K/t^{e_0},
 \quad K_i=Lt^{e_i},\quad b=t^{e_0+p+2}.
\]
Abbreviate $U_S=U_S((\log K_{|S|})/n)$ and
$W'=\sum_S\widetilde U_S\subseteq W_n(s)$. Define
\[
 V_S=U_S\cap\bigcap_{I\subsetneq S}
 \ker(\Pi_{U_I}\otimes I_{S\setminus I}),\qquad
 Q_S=\Pi_{V_S},\qquad k_S=\dim V_S\le PK_{|S|}.
\]
For nested sets the smaller central projector commutes with every
simultaneous permutation on the larger side, hence with the larger
central projector. The sum of the smaller extended spaces inside $AS$
therefore reduces $\Pi_{U_S}$. Splitting along that sum and its orthogonal
complement, then inducting on size, gives $W'=\sum_S\widetilde V_S$.

Let $d=\|\Pi_{(W')^\perp}x^{\otimes n}\|^2\ge d_n(s)$ and assume $d>0$,
the other case being trivial. Its normalized residual $v$ is invariant
under synchronous permutations, since $W'$ is invariant. Write
$\rho_{AI}$ for its reduced density matrix and
$Q_{S,I}=\operatorname{Tr}_{S\setminus I}Q_S$ for $I\subseteq S$.
For $i=|I|$ we have
\[
 \|\rho_{AI}\|_\infty\le P/K_i,\qquad
 \|Q_{S,I}\|_\infty\le Pk_S/K_i\quad(I\subsetneq S).
\]
Indeed the operators commute with synchronous permutations on $AI$
and have support orthogonal to $U_I$ in the indicated cases.
Every positive eigenvalue thus has multiplicity at least $K_i/P$.
The traces are $1$ and $k_S$.

Contract each helper with an independent standard circular complex Gaussian
bra, reusing that bra in all contractions. Denote the resulting $AB$
coefficient matrices of $x^{\otimes n},v$ by $X,Y$. Contract orthonormal
basis columns of $V_S$ along $S$ to obtain a matrix $F_S$ with $k_S$
columns on $A$. Concatenating gives $F$ and pointwise
$X=\sqrt d\,Y+FZ$ for some $Z$, by the decomposition of $W'$.
With $\|\cdot\|_2$ the Hilbert--Schmidt norm,
\begin{align*}
 \mathbb E\|F_S^*F_T\|_2^2
 &=\sum_{I\subseteq S\cap T}\operatorname{tr}(Q_{S,I}Q_{T,I}),\\
 \mathbb E\|F_S^*Y\|_2^2
 &=\sum_{I\subseteq S}\operatorname{tr}(Q_{S,I}\rho_{AI}),\\
 \mathbb E\|Y\|_2^2&=1,\qquad
 \mathbb E\operatorname{tr}[(YY^*)^2]
 =\sum_S\operatorname{tr}(\rho_{AS}^2)\le 2^hP/L .
\end{align*}
Indeed $\|C^*D'\|_2^2$ is the trace of $CC^*\otimes D'D'^*$
against swap on $A$. Before contraction the two factors come from
$Q_S,Q_T$ or from tracing $B$ out of $vv^*$. Each shared helper inserts
$\mathbb E(gg^*)^{\otimes2}=I+\mathrm{Swap}$ and each unshared one
inserts $\mathbb E gg^*=I$. Expanding leaves swap on $AI$, giving
the displayed traces.

Since $\mathbb E F_S^*F_S=I$, the terms $I=S=T$ cancel in
$\mathbb E\|F^*F-I\|_2^2$. Terms $I=S\subsetneq T$ vanish by support,
as do their reversals. The others have two strict inclusions and are at most
\[
 Pk_S k_T/K_i\le P^3 L t^{2e_{i+1}-e_i}\le Lt^{-p-6}.
\]
In the second sum $I=S$ vanishes and the rest are at most
$Pk_S/K_i\le t^{-6}$. Let $R$ project onto left singular directions of
$F$ with singular value at least $1/\sqrt2$, and let $u$ count eigenvalues
of $F^*F$ below $1/2$, including zeros. Then
\[
 \mathbb E u\le4\mathbb E\|F^*F-I\|_2^2=O_h(Lt^{-p-6}),\qquad
 \mathbb E\|RY\|_2^2\le2\mathbb E\|F^*Y\|_2^2=O_h(t^{-6}).
\]
For $T_j(C)=\sum_{i>j}\sigma_i(C)^2$ in decreasing singular order,
\[
 T_M(X)\ge d\,T_{M+u}((I-R)Y).
\]
In fact, project any rank-$M$ approximant by $I-R$ and subtract
$(I-R)FZ$, of rank at most $u$, then use the best rank approximation
identity. Projection cannot increase singular values. The leading $M+u$
squared singular values of $(I-R)Y$ therefore sum to at most
$\sqrt{(M+u)\operatorname{tr}[(YY^*)^2]}$ pointwise.
Cauchy--Schwarz in expectation, without any independence
assumption on $u$ and $Y$, gives
\[
 \mathbb E T_M(X)\ge d\left(1-O_h(t^{-6})
 -\sqrt{(M+\mathbb E u)2^h P/L}\right).
\]
The root is $O_h(t^{-1})$ since $M\le L/(Pt^2)$.

For clarity we give an elementary concentration procedure in place of
optimizing each leaf by Vidal (1999, unnumbered theorem, Eq.~(3),
\cite{vidal}).
In ordered Schmidt bases put $w_i=\sigma_i(X)^2$, padded with zeros.
Alice measures consecutive groups of $M$ indices, discarding any incomplete
group. In group $j$ starting at $(j-1)M+1$, declare failure if $w_{jM}=0$.
Otherwise apply the diagonal success filter $\sqrt{w_{jM}/w_i}$
and relabel the common indices locally. The unnormalized success mass is
\[
 M\sum_{j\ge1} w_{jM}\ \ge\ \sum_{i>M}w_i=T_M(X),
\]
because each endpoint dominates every entry of the next group.
The Gaussian average of the tail equals the expected sum of tails over
actual independent Haar basis outcomes. Indeed the tail is separately
quadratic under scalar rescaling, Gaussian directions are uniform and
each mean squared radius equals the number of columns. Unnormalized
masses already include the Born weights. No $R,F$ or cut measurement
is required physically.
\end{proof}

\subsection{Products, closure and the exact separable converse}

Set $c_n(s)=-n^{-1}\log d_n(s)$ with $-\log0=+\infty$. For protocols with success $p_n'$ define
\[
 E_x(s)=\inf\{\limsup_n -n^{-1}\log p_n':\liminf_n n^{-1}\log M_n\ge s\}.
\]

\begin{theorem}\label{a1:rate}
For $0\le s\le D$,
\[
 E_x(s)=\sup_{\epsilon>0}\inf_{n\ge1}c_n((s-\epsilon)_+),\quad
 R^*(r)=\max\{s\in[0,D]: E_x(s)\le r\}\quad(0\le r<\infty),
\]
where $R^*$ is the optimal rate under exponent budget $r$.
The exponent is convex, lower semicontinuous and nondecreasing, is
attained whenever finite, and is unchanged if SEP is allowed or helpers
must measure first independently. Set $E_x(s)=+\infty$ for $s>D$.
For every positive integer $M$ and every $n$,
\[
 p_n^{\rm SEP}(M)\le 2^{-n E_x((\log M)/n)} .
\]
\end{theorem}
\begin{proof}
For a single cut, a parent label $\nu$ meeting child labels $\lambda,\mu$
on two blocks must satisfy $\nu\preceq\lambda+\mu$ in dominance order.
Indeed the parent central projector commutes with both child projectors,
and a highest weight of their joint component is a weight of the tensor
product of the two child general linear modules. Each child weight has
decreasing rearrangement majorized by its highest weight, giving the
partial sum inequalities. Schur concavity and concavity of entropy
therefore give, simultaneously by inclusion for each cut,
\[
 G_n(s)\otimes G_k(t)\subseteq G_{n+k}(u),\qquad
 d_{n+k}(u)\ge d_n(s)d_k(t),\qquad u=(ns+kt)/(n+k).
\]
The second assertion follows by projecting onto the smaller space.

The closure of the union of the finite epigraphs
$\{(s,r):0\le s\le D,\ c_n(s)\le r<\infty\}$ is convex by repeating
two blocks in arbitrary limiting length proportions. It is downward
closed in rate and upward closed in cost. Its lower boundary is the
displayed regularization: any converging sequence bounds each lower
threshold's infimum from above, and conversely one may approximate those
infima at thresholds increasing to $s$ and raise costs as necessary.
At zero $d_n(0)=1$. This proves the asserted shape properties.

For any positive rate $s$ and $0<t<s$, Theorem~\ref{a1:block} gives
$(1-o(1))p_n'\le d_n(t)$ even for SEP since $a(n)2^{nt}/M_n\to0$.
Taking exponents and then the supremum over $t$ proves the lower bound.
Ranks above the smaller terminal dimension to power $n$ are impossible
by the product Kraus argument. Conversely, for a fixed finite point
$(t,c_k(t))$, $t>0$, write $n=qk+j$, $0\le j<k$. Padding at rate zero
gives $d_n(qkt/n)\ge d_k(t)^q$. The direct bound achieves log rank
at least $qkt-O(\log n)$ and probability at least $(1-o(1))d_k(t)^q$.
Rate zero is free. Given points approaching a finite boundary value,
use the $i$th construction from a strictly increasing switching length
beyond which its rate loss and excess exponent are each at most $1/i$.
This proves attainability along all lengths and the budget formula.
Finally repeat any fixed successful SEP instrument independently, padding
a bounded remainder. Its rate and exponent are exactly the original
normalized log rank and negative log probability in the limit. Taking
the supremum over instruments proves the single-block converse without
a polynomial factor.
\end{proof}

\begin{corollary}\label{a1:interior}
At positive rates interior to the finite domain, $c_n(s)\to E_x(s)$
and the literal ranks $\lceil2^{ns}\rceil$ have limiting optimal success
exponent $E_x(s)$ for both operation classes. With only positivity of
success required, the supremal rate is
$\sup\{s\in[0,D]:d_k(s)>0\text{ for some }k\}$.
\end{corollary}
\begin{proof}
Approach $s$ from the right by finite boundary points and approximate
each by a finite block still strictly to the right. Repeating and padding
as above bounds both upper limits by continuity of a finite convex
function in the interior, since the direct theorem allows every smaller
target. The reverse bounds follow from regularization and the SEP bound.
For positivity the same padding construction suffices, and every finite
positive conversion has finite cost at its own rate by repetition.
\end{proof}

\begin{remark}
The literal-rank conclusion need not follow at the right endpoint.
For $0<s\le D$ one may equivalently write
\[
 E_x(s)=\sup_{0<t<s}\limsup_n -n^{-1}\log D_n(\lfloor2^{nt}\rfloor).
\]
Indeed for $0<\delta<\min(t,s-t)$ Theorem~\ref{a1:block} bounds this
distance above by $d_n(t-\delta)$ and below by
$(1-o(1))d_n(t+\delta)$, using target $\lfloor2^{n(t+\delta)}/b(n)\rfloor$
for the latter. The first estimate yields at least $E_x(s)$ after taking
the supremum. For finite $E_x(s)$ the second gives the reverse by padding
a finite block above $t+\delta$ with cost arbitrarily close to $E_x(s)$.
\end{remark}

\section{The direct regime and sharp finite-size estimates}\label{direct}
To bound the probability of failure, we can follow each cut
separately. A helper measurement removes one party and leaves fewer
cuts. We bound the spectral tail on each remaining cut in terms of
the two ways of placing the measured party on the original cut.
This permits a different exponential tilt for each cut.

For a positive matrix $R$ write
\[
 F_t(R)=\operatorname{tr}[(R-tI)_+],\quad
 B_t(R)=\sum_{\lambda>t}\lambda,\quad
 J_{t,q}(R)=\sum_\lambda\lambda\min\{1,(\lambda/t)^q\}
\]
with eigenvalues counted with multiplicity. We use the same functions
of a rectangular matrix $X$ by explicitly inserting $XX^*$.
Write $\rho_S$ for the marginal on $AS$.
\begin{theorem}[Dimension-free failure comparison]\label{fail}
For every fixed $h$ and $q>0$ there is $C_{h,q}<\infty$ such that
for every pure input and integer $M\ge1$,
\[
 \max_S F_{1/M}(\rho_S)\le 1-p^{\rm SEP}(M)
 \le 1-p^{\rm LOCC}(M)\le C_{h,q}\sum_S J_{1/M,q}(\rho_S).
\]
The last bound uses adaptive single-helper measurements and an exact
two-terminal filter. The smooth contribution from small eigenvalues
cannot simply be omitted from this proof.
\end{theorem}
\begin{proof}
For the lower bound keep all Schmidt terms above $1/M$ on one cut. If
their count is $k$, the rank converse (Theorem~\ref{a1:block}) gives
$(1-k/M)p\le1-B_{1/M}$ and hence the claim.

At a helper diagonalize its current marginal. In that basis write
the tensor slices across any remaining separating cut as $A_i$. For
independent uniform signs $\epsilon_i$ the contraction
$X=\sum_i\epsilon_i A_i$ has squared norm one by orthogonality.
Effects $2^{-d}|\epsilon\rangle\langle\epsilon|$ sum to the identity
in dimension $d$ and every outcome has probability $2^{-d}$.
The two parent cuts have spectra given by
$R=\sum A_iA_i^*$ and $S'=\sum A_i^*A_i$ (up to transpose).
The estimates below also hold conditionally for standard circular
Gaussian coefficients without normalization.

For any integer $l\ge2$ one has
\begin{equation}\label{moment}
 \mathbb E\operatorname{tr}[(XX^*)^l]
 \le c_l\big(\operatorname{tr}R^l+\operatorname{tr}(S')^l\big).
\end{equation}
For completeness use the Hermitian dilation $Z$ of $X$ and write
$Z=\sum g_iD_i$ with real standard Gaussians, splitting complex
coefficients into two real parts. Then $\sum D_i^2=R\oplus S'$.
Gaussian integration by parts expands $\mathbb E\operatorname{tr}Z^{2l}$
as the sum over $i$ and $0\le j\le2l-2$ of
$\mathbb E\operatorname{tr}D_i Z^jD_i Z^{2l-2-j}$.
In an eigenbasis of $Z$, weighted arithmetic-geometric mean and
symmetry of $|(D_i)_{ab}|^2$ bound each trace by
$\operatorname{tr}D_i^2|Z|^{2l-2}$. Trace and scalar H\"older give
the bound with $(2l-1)^l$. For signs apply Jensen conditional on the
signs of real Gaussians, at cost $(\pi/2)^l$.

Let $P,Q$ retain eigenvalues at most $t$ on the two parents.
Deleting the other rows and then columns reduces $F_t$ by at most
the lost squared norm. Indeed on the opposite Gram matrix each
deletion subtracts a positive matrix and the variational formula
$F_t(R)=\max_{0\le L\le I}\operatorname{tr}L(R-tI)$ applies.
The expected loss is at most $B_t(R)+B_t(S')$. The new variances
are bounded by $PRP$ and $QS'Q$. Thus
\begin{equation}\label{step}
 \mathbb E F_t(XX^*)\le
 \sum_{U=R,S'}\left[B_t(U)+c_l t^{1-l}
                   \sum_{\lambda\le t}\lambda^l\right].
\end{equation}
Only the proof uses $P,Q$. Since $B_v\le 2F_{v/2}$ and
$J_{t,q}=\int_0^1 q u^{q-1} B_{ut}\,du$, taking $l-1>q$
and integrating \eqref{step} yields
$\mathbb E J_{t,q}(XX^*)\le C_q(J_{t,q}(R)+J_{t,q}(S'))$.
Indeed for $a=\lambda/t<1/2$ split at $2a$ and integrate
$(2a/u)^{l-1}$ above the split. This iterates over the helpers.
Finally cap the squared Schmidt coefficients at $t=1/(2M)$ by
a local filter. If the retained mass is at least $1/2$, Nielsen's
criterion gives exact conversion after success. Otherwise count
the whole outcome as failure, costing at most $2F_t$ in either
case. Use $J_{t,q}\le2^qJ_{1/M,q}$.
\end{proof}

We follow the sign measurement and convex-hull construction of Vrana (2025, arXiv:2507.13778, Proposition 3.2 and Theorem 3.8) and the simultaneous-cut iteration in his Section 6. The estimate below depends only on the cut min-entropy and the number of helpers, even for arbitrarily large ambient dimensions.
\begin{proposition}[Deterministic one-shot guarantee]\label{det}
Put $u=-\log\max_S\|\rho_S\|_{\rm op}$. A deterministic separated
protocol has rank at least $\max\{1,\lfloor 2^u/[K_h(1+u)]^h\rfloor\}$
with $K_h=8(h+9)$ independent of the dimensions.
\end{proposition}
\begin{proof}
At a node of the sign protocol let $b\ge 2^{-u}$ bound all current
cut norms. Set $l=\lceil u\rceil+h+8$. Since $c_l\le(4l)^l$ in
\eqref{moment} and parent trace powers are at most $b^{l-1}$,
the probability of any child norm exceeding $8lb$ is at most
$2^{h+1-l}/b\le 2^{-7}<1/60$ by Markov and a union bound.
There is a complete measurement supported on good signs. Indeed
consider the vectors $(\epsilon_i\epsilon_j)_{i<j}$. Every nonzero
real linear form $Y$ on them is centered with variance $\sigma^2$
equal to its squared coefficient norm. Its fourth moment is at most
$15\sigma^4$: expand, replace coefficients by absolute values and
signs by independent standard real Gaussians. Only even multiplicities
survive, with moments at least one. The resulting quadratic form
has zero trace and the same variance. Diagonalization gives
$\sum_i t_i(g_i^2-1)$ with $2\sum t_i^2=\sigma^2$, whose fourth
moment is $3\sigma^4+48\sum_i t_i^4$. Interpolation gives
$\mathbb E|Y|\ge\sigma/\sqrt{15}$. Both positive and negative parts
have mean at least $\sigma/(2\sqrt{15})$, so each strict sign occurs
with probability at least $1/60$ by Cauchy--Schwarz. Thus the convex
hull for good signs contains zero by separation. Convex weights
$w_\epsilon$ realizing zero give effects
$w_\epsilon|\epsilon\rangle\langle\epsilon|$ summing to identity.
The one-dimensional case is immediate. Carath\'eodory gives at
most $1+\binom d2$ outcomes per node. Iterate and apply Nielsen's
criterion with largest probability at most $(8l)^h2^{-u}$.
\end{proof}

\begin{theorem}[Reliability and deterministic rate]\label{reliability}
Let $I_S$ be $-\log\lambda$ with probability $\lambda$ on the
positive spectrum of $\rho_S$, $m_S=\min I_S$, $m_*=\min_S m_S$,
$H=\min_S\mathbb E I_S$. Define
\[
 L_S(s)=\sup_{a\ge0}\{-as-\log\mathbb E 2^{-a I_S}\},\qquad
 L(s)=\min_S L_S(s).
\]
For a sequence of protocols with ranks $M_n$ and actual success probabilities $p'_n$, define its failure exponent as $\liminf_n -n^{-1}\log(1-p'_n)$, with $-\log 0=+\infty$. We optimize over sequences with $\liminf_n n^{-1}\log M_n\ge s$. The deterministic rate, requiring $p'_n=1$ at every length, is $m_*$. For $m_*<s\le H$ the optimal failure exponent equals $L(s-)$ for both LOCC and SEP. At $s\le m_*$ it is infinite, and above $H$ it is zero.
For fixed $m_*<s<H$ away from the finite set of $m_S$,
at $M=\lceil2^{ns}\rceil$ the sharper estimate is
\[
 1-p_n(M)=\Theta_x(n^{-1/2}2^{-nL(s)})
\]
with constants allowed to depend on $s,h$. For a required failure
exponent $r>0$ the largest asymptotic rate is
$\min_S\min_{Q:D(Q\Vert P_S)\le r}\mathbb E_Q I_S$,
where $P_S$ is the spectral law (one atom per eigenvalue index).
\end{theorem}
\begin{proof}
Apply Proposition~\ref{det} to $n$ copies with $u=nm_*$.
The converse follows from Theorem~\ref{fail}. The deterministic
rate was anticipated in Vrana, arXiv:2507.13778, Section 6.

For $m_S<s<H$ the unique positive tilt $a$ giving mean $s$
under $P_a\propto 2^{-aI_S}P_S$ is finite. Under this law any
unit interval for the sum has probability $O(n^{-1/2})$ by
Berry--Esseen. The interval $[-K,-2]$ for the sum minus $ns$
has probability at least $c/\sqrt n$ for sufficiently large fixed
$K$ by the same bound. Undoing the tilt multiplies probabilities
pointwise by $2^{-nL_S(s)}2^{a(\sum I_S-ns)}$. This gives the
lower bound via $F_{1/M}$ and the upper via $J_{1/M,q}$ by
summing unit intervals on either side, with $q>a$. For $s<m_S$
use $J_{1/M,q}\le 2^q2^{-nq(m_S-s)}$ and choose one sufficiently
large $q$ for all cuts. This proves the sharp estimate, including
lattice spectra. For $m_*<s\le H$, take $s_j\uparrow s$ in $(m_*,H)$ avoiding
all $m_S$. For each fixed $j$, every admissible sequence eventually
has rank at least $\lceil2^{ns_j}\rceil$, giving the converse by
monotonicity. For attainment switch to the protocol at $s_j$ beyond
a length at which its failure exponent stays above $L(s_j)-1/j$,
choosing the switching lengths strictly increasing. At $s=m_*$ the closed exponent is infinite.
No sharp prefactor is asserted at a cut endpoint.

Finally the scalar tilt formula equals
$\min_{\mathbb E_Q I_S\le s}D(Q\Vert P_S)$ by Gibbs' inequality
and tilting, including the limiting law on the smallest values.
The left limit uses the infimum for strict inequality. Thus for
$r>0$ one can equivalently minimize the mean over $D<r$ and
take its infimum, equal by mixing with $P_S$ to the stated closed
minimum. For $s>H$ the rank converse on a minimum cut makes
success tend to zero by the law of large numbers (keep terms
above $2^{-n(H+s)/2}$). This also handles the case $H=m_*$.
\end{proof}

\begin{remark}[Why the left limit matters]
At $H>m_*$ the same diagonal and converse arguments from below
give $L(H-)$, which need not vanish if all entropy minimizers
are flat. For instance take two independent links in series
with one repeater. Give the first link one weight $1/2$ and
256 weights $1/512$, and the second three weights $1/4$ and
two weights $1/8$. Then $H=9/4$, $m_*=1$ and
$L(2-)=1-h_2(1/8)>\log(4/3)=L(2)$: the second link enters
at its smallest surprisal. Replacing it by a uniform rank-four
link gives $H=2$ with $L(H-)>0$.
\end{remark}

The failure-budget formula gives the onset of the deterministic
plateau. If $g_S$ is the multiplicity of the largest eigenvalue,
the threshold for attaining only $m_*$ is
$\min_{S:m_S=m_*}(m_*-\log g_S)$, possibly zero.
Indeed the mean reaches $m_*$ only on these cuts and only for
laws supported on their maximal eigenspace. Conditioning $P_S$
on that set minimizes divergence. This qualifies the final
equivalence following Eq.~(114) of arXiv:2507.13778v1 when
the maximum is degenerate. A uniform Bell spectrum already
gives threshold zero. The nonflat spectrum $(2/5,2/5,1/5)$ with
a spectator helper gives $\log(5/4)$ instead of $\log(5/2)$.
The variational formulas (112)--(114)
themselves agree with ours: the multiplier for the divergence
constraint gives $\sup_{a>0}(-\log\mathbb E 2^{-aI_S}-r)/a$
with limiting values allowed.

\section{From simultaneous tails to ordered one-copy scalings}\label{a1:scaling}

For a permutation of the $h$ helpers let $\mathcal C=(L_0,\ldots,L_h)$
be its prefix chain, where $L_i$ consists of $A$ and the first $i$
helpers. Operators on a prefix are extended by identity, and $T>0$
means positive definite. For any invertible operator on a prefix put
\[
 \ell_s(T)=\min_{q:\,H(q)\ge s}\sum_j q_j\log\sigma_j(T),
\]
where $q$ ranges over probability vectors of the prefix dimension and
$\sigma_j(T)$ are singular values. All logarithms are binary except
where $\ln$ is written.

\begin{theorem}\label{a1:chain}
For unit $x$ and $0\le s\le D$ the exact heralded exponent is
\begin{equation}\label{a1:formula}
 E_x(s)=2\max_{\mathcal C}\ \sup_{T_i>0\ {\rm on}\ L_i}
 \left(\sum_{i=0}^h\ell_s(T_i)-\log\|T_h\cdots T_0 x\|\right).
\end{equation}
The value may be infinite and the inner supremum need not be attained.
The matrices act on a single copy and serve as certificates.
The achievable rate at finite budget $r\ge0$ is the largest $s\in[0,D]$ for which
the right side is at most $r$.
\end{theorem}

\paragraph{Why a chain suffices.}
Restricting the comparison to one chain gives a lower bound on the
cost. The difficulty is to reverse this inequality without projecting
onto crossing cuts in succession. In Appendix~\ref{envproof} we
represent the regularized cost by a plurisubharmonic envelope.
For nested cuts, successive minimizations give the ordered product
in \eqref{a1:formula}. To pass between orders, we compare the Schur
label entropy with the marginal entropy on permutation-invariant
vectors. Strong subadditivity then holds for the former up to a
finite-degree error. Correcting for this error before taking the limit
lets us combine the chain bounds.

\subsection{Why individual cuts can give the wrong exponent}
With two helpers there are only two maximal chains. The following
example separates the stronger chain from every test obtained by
deleting even one of its cuts. For a subchain the test retains only
its matrix factors in \eqref{a1:formula}.

\begin{proposition}\label{a7:example}
Let \(q=(4/5,1/5)\), \(K=\left(\begin{smallmatrix}7/8&1/2\\1/8&1/2\end{smallmatrix}\right)\),
and define laws on binary triples by
\[
 Q(a,b,c)=q_cK_{b,c}K_{a,b},\qquad
 P(a,b,c)=Q(a,b,c)q_aq_bq_c/Z,\qquad Z=433/1250.
\]
In party order \(A,C,D,B\) take the unit state
\[
 x=\sum_{a,b,c}\sqrt{P(a,b,c)}
 |a,a\oplus b,b\oplus c,c\rangle .
\]
With \(s_0=H(q)\) and \(r=\log Z+3s_0\), one has
\(R^*(r)=s_0\) and \(E_x(s_0)=r\).
Each proper nonempty subchain of \(A,AC,ACD\), and the entire chain
\(A,AD,ACD\), permits rate at least \(s_0+1/360\) at budget \(r\).
In particular each of these tests has exponent strictly less than \(r\)
at rate \(s_0\).
\end{proposition}

Appendix~\ref{a7:section} proves the separation using a dual formula
for the chain cost. The order in the example matters even though
neither helper has to wait for the other to measure.

\section{Logarithmic rank accuracy and moderate deviations}
\label{a4:section}

We return to the entropy threshold. Write $\rho_S$ for the marginal
on $AS$ and extend subsystem operators by identities. Put

\[
 H_S=H(\rho_S),\qquad H=\min_S H_S,\qquad
 \mathcal L=\{S:H_S=H\},
\]
\[
 D_S=-\log\rho_S-H_S I,\quad a_S=D_Sx .
\]
Use any finite scalar for the surprisal on each kernel. With a standard
Gaussian $g$ on the underlying real Hilbert space, set
$Z_S=\Re\langle g,a_S\rangle$ and $Y=\min_{S\in\mathcal L}Z_S$.
For $n$ copies let $p_n(M)$ denote the supremal heralded success
probability for an exact maximally entangled pair of rank $M$, under
either LOCC or SEP. Write $E_x(s)$ for the minimum asymptotic success
exponent at rate at least $s$ (allowing sublinear log-rank losses),
and $R^*(r)$ for the supremal rate at exponent at most $r$.

Two facts let us work at the scale of fluctuations. First, a small
shift of each threshold lets us replace the common high projection
by an alternating sum over chains (Appendix~\ref{a3:section}).
Second, on each chain the logarithms of the Specht dimensions admit
a joint normal approximation (Appendix~\ref{chainproof}).
The Schur projections on a chain commute, even though the marginal
logarithms need not. We now show how these two facts give a single
Gaussian minimum over all minimizing cuts.

\subsection{From nested cuts to operational ranks}

We use Theorems~\ref{a1:block} and~\ref{a3:sieve} with adjustable thresholds.
The joint remainder $d_n(s)$ is the squared mass in the common kernel
of the Schur projections $1_{\{H(\lambda_S/n)<s\}}$ over all cuts.
For $N\ge n+1$, with a fixed sufficiently large $b$, the finite-block
comparison gives
\begin{align}
 p_n(M)&\ge (1-O(N^{-1}))d_n((\log M+b\log N)/n),\label{a4:direct}\\
 p_n(M)&\le (1-N^{-1})^{-1}d_n((\log M-b\log N)/n)
 \label{a4:converse}
\end{align}
when the latter threshold is nonnegative. Here and below the direct
bounds are realized by LOCC and the converses hold for SEP.
For clarity, the adjustable $N$ in the direct estimate follows by
using $P=N^p$ for all polynomial dimension bounds in the finite-block
proof, $e_h=0$, $e_{i-1}=3e_i+4p+6$, and
$L=2^{ns}N^{-e_0}$ with $b=e_0+p+2$. The discarded squared mass
is $O(N^{-6})$ and the expected number of bad directions is
$O(LN^{-p-6})$, since $P^3N^{2e_{i+1}-e_i}\le N^{-p-6}$.
The remaining relative loss is at most
$\sqrt{(M+O(LN^{-p-6}))2^h P/L}=O(N^{-1})$.
Increasing $b$ only weakens the bounds. The converse uses total
separating rank at most $2^hP2^{ns}\le M/N$.

Chain inclusion--exclusion gives the common high mass
for low events $f_S\le K N^{L_03^{|S|}}$ as
\begin{equation}\label{a4:sieve}
 \sum_{\mathcal C}(-1)^{|\mathcal C|}
 \Pr(f_S\le K N^{L_03^{|S|}}\ \forall S\in\mathcal C)+O(N^{-1}),
\end{equation}
over all strict chains, including the empty one, with $L_0$ fixed
sufficiently large. Since $0\le nH(\lambda_S/n)-\log f_S\le p\log N$,
choosing $\log K=ns\pm b'\log N$ for sufficiently large $b'$ brackets
$d_n(s)$ by these high masses, the plus sign giving the lower bound.
This uses inclusion of each low space and hence of their sums.

\begin{theorem}\label{a4:rank}
For bounded $t=(\log M-nH)/\sqrt n$,
\[
 p_n(M)=\Pr(Y>t)+O(\log(n+1)/\sqrt n)
\]
uniformly, excluding $|t|<C_1\log(n+1)/\sqrt n$ if any minimizing
cut has $a_S=0$. For every fixed $0<\gamma<1$, the largest rank
achievable with success at least $\gamma$ satisfies
\[
 \log M_n^*(\gamma)=nH+\sqrt n\,b_\gamma+O(\log(n+1)),\qquad
 b_\gamma=\sup\{t:\Pr(Y\ge t)\ge\gamma\}.
\]
\end{theorem}
\begin{proof}
If $H=0$ a product cut forces rank one and $Y=0$. Otherwise use
$N=n+1$ in the comparisons. A chain containing a nonminimizing cut
contributes exponentially little in absolute value: its low event
requires a linear downward deviation of the bounded independent
surprisals or a linear discrepancy in the single-cut tail bound.
The former has exponentially small probability by the exponential
moment bound at a small fixed negative parameter.
On minimizing chains apply Theorem~\ref{a4:chain}. All threshold
shifts are $O(\log N)$, absorbed by bounded marginal Gaussian densities
or by choosing $C_1$ large enough to keep deterministic decisions
unchanged.

For completeness, strong subadditivity gives closure of $\mathcal L$
under union and intersection and equality in the submodular inequality
there (see Ruskai, 2002, Eq.~(3) preceding Theorem~1,
\cite{ruskai}).
Differentiating its nonnegative slack at $x$ gives
\begin{equation}\label{a4:mod}
 a_S+a_T=a_{S\cap T}+a_{S\cup T}\qquad(S,T\in\mathcal L).
\end{equation}
Indeed the entropy derivative in a unit-sphere tangent direction $v$
is $2\Re\langle v,a_S\rangle$ by differentiation on the positive
spectral cluster. New singular values of the coefficient matrix are
$O(|\tau|)$ at displacement $\tau v+O(\tau^2)$ by the singular value
perturbation inequality, so their entropy contribution is
$O(\tau^2|\ln|\tau||)$. All the vectors are orthogonal to $x$.

For each Gaussian sample the values $Z_S$ obey the same identity.
In the subposet $Z_S\le t$ the signed chain sum equals one if empty.
Otherwise choose a global minimizer $U$ in $\mathcal L$.
The map $S\mapsto S\cup U$ preserves the subposet by
\eqref{a4:mod}. Delete maximal nonfixed elements successively.
In chains through a deleted element toggle its image, which is
contained in every remaining strict successor. Thus the sum is
unchanged. The remaining least element $U$ can itself be toggled,
giving zero. Taking expectations yields the probability assertion.

For inversion, at a threshold with survival strictly between zero
and one, after dropping any vacuous deterministic constraints, the
Gaussian upper region is a full-dimensional proper polyhedron.
A bounded patch in the relative interior of a facet, away from
other supporting planes, has positive area (a single endpoint in
dimension one). Moving the threshold by $\delta$ sweeps a strip
of width at least $c|\delta|$ there, since even coincident constraints
move in the same direction with finitely many positive speeds.
The Gaussian density has a positive lower bound on a compact
neighborhood. Thus each required probability margin is at least
linear in the displacement unless already strictly positive.
At a jump at zero, the positive side has zero survival and on the
negative side the same argument applies after deleting zero normals,
or there is already a strict margin. Constant $Y$ gives strict
margins on both sides. These cases exhaust the possibilities since
the support of $Y$ is an interval by continuity and full Gaussian
support, and atoms require a constant coordinate. Taking thresholds
$b_\gamma\pm C_2\log(n+1)/\sqrt n$ with $C_2$ sufficiently large
and rounding the ranks gives strict bounds on both sides of $\gamma$,
so attainment of a probability supremum is unnecessary.
\end{proof}

At an atom one still has, whenever $(\log M_n-nH)/\sqrt n\to b$,
\[
 \Pr(Y>b)\le\liminf_n p_n(M_n)\le\limsup_n p_n(M_n)\le\Pr(Y\ge b).
\]
This follows by thresholds $b\pm\delta$ and then $\delta\downarrow0$,
using rank one when the lower threshold is negative in log rank.

\subsection{Both moderate-deviation regimes and exact saturation}

\begin{theorem}\label{a4:moderate}
Set
\[
 V=\min_{w\in\operatorname{conv}\{a_S:S\in\mathcal L\}}\|w\|^2,
 \qquad W=\max_{S\in\mathcal L}\|a_S\|^2 .
\]
For any $a_n>0$ with $a_n\to0$ and $na_n^2\to\infty$, put
$M_\pm=\lceil 2^{n(H\pm a_n)}\rceil$. Then
\[
 \lim_n\frac{-\log p_n(M_+)}{na_n^2}=\frac1{2\ln(2)V},
 \qquad
 \lim_n\frac{-\log(1-p_n(M_-))}{na_n^2}=\frac1{2\ln(2)W},
\]
with zero denominators interpreted as infinity. If $V>0$, then
\[
 E_x(H+a)\sim\frac{a^2}{2\ln(2)V}\quad(a\downarrow0),
 \qquad R^*(r)=H+\sqrt{2\ln(2)Vr}+o(\sqrt r)\quad(r\downarrow0).
\]
If and only if $V=0$, $R^*(r)=H$ for every finite $r\ge0$.
In this case no positive-probability SEP branch has log rank above
$nH$ at any block length.
\end{theorem}
\begin{proof}
Let $w$ attain the minimum. Among convex representations choose one
maximizing $\sum_S\theta_S|S|^2$ by compactness. Moving equal positive
weights from incomparable sets to their intersection and union
preserves $w$ by \eqref{a4:mod} and increases this objective by twice
the moved weight times $|S\setminus T||T\setminus S|$. Thus the
support is a chain, indexed in increasing order.

We give the needed direction of ordered scaling explicitly. For
positive definite prefix operators $T_i$ put
$\ell_s(T_i)=\min_{H(q)\ge s}\sum_j q_j\log\sigma_j(T_i)$,
where $\sigma_j$ are the singular values. Then
\begin{equation}\label{a4:scale}
 E_x(s)\ge2\left(\sum_i\ell_s(T_i)-\log\|T_m\cdots T_1x\|\right).
\end{equation}
Indeed take the normalized joint good projection of $x^{\otimes n}$
at threshold $s'$ (zero mass needs no estimate). Apply
$(T_i^{-1})^{\otimes n}$ to this vector in increasing order.
Earlier factors preserve the current Schur label by permutation
symmetry. On a good label each normalized weight is majorized by
$\lambda/n$ since columns of semistandard tableaux are strictly
increasing, so any $k$ letters occupy at most the first $k$ rows'
total size. Its entropy is at least $s'$. Diagonalization thus bounds
the norm factor by $2^{-n\ell_{s'}(T_i)}$. Pairing with
$(T_m\cdots T_1x)^{\otimes n}$ preserves the original pairing
$\sqrt{d_n(s')}$ by inverse adjoints. Apply \eqref{a4:converse}
at rates tending from below to $s$, then use compactness of the
probability simplex for left continuity of $\ell_s$. At zero the
inequality follows from minimum singular values. Rates above
$\log\min(\dim A,\dim B)$ are impossible by terminal ranks.
Repeating a single successful protocol independently also gives
$p_n(M)\le2^{-nE_x((\log M)/n)}$ by the common SEP converse and
LOCC exponent, with unused copies discarded.

If $V=0$, use $T_i=2^{t\theta_iD_i}$, assigning surprisal $L$
on every kernel. Lemma~\ref{a4:null} makes the norm in
\eqref{a4:scale} one. For $d_i=\dim(AS_i)$ the Gibbs inequality
applied to the normalized weights proportional to the eigenvalues
of $2^{-D_i}$ gives
\[
 \ell_s(T_i)\ge t\theta_i(s-H-\log(1+d_i2^{-L})) .
\]
For $s>H$ choose $L$ large and let $t\to\infty$.
The repetition bound precludes even a single positive-probability
conversion. Theorem~\ref{a4:rank} attains rate $H$ at exponent zero.

For $V>0$ use natural units temporarily. Put $h_0=H\ln2$,
$v=V(\ln2)^2$, and for $0<z<1$ take
\[
 K_i=-\theta_i\ln((1-z^2)\rho_i+z^2I/d_i),\qquad T_i=e^{zK_i/2}.
\]
Gibbs' inequality in \eqref{a4:scale} gives
$(\ln2)E_x(s)\ge zs\ln2-\ln\|T_m\cdots T_1x\|^2$.
Writing $K=\sum_i K_i$ and expectations in $x$, the squared norm is
\[
 1+z\langle K\rangle+\tfrac12 z^2\langle K^2\rangle
 +O(z^3(1+|\ln z|)^3).
\]
Indeed the two adjoint orders pair each mixed term symmetrically,
and all operator norms are $O(1+|\ln z|)$. On $x$,
$Kx=h_0x+(\ln2)w+O(z^2)$ since only positive eigenvalues contribute.
The natural log is $zh_0+z^2v/2+o(z^2)$. Taking $z=a\ln2/v$
gives the lower bound on $E_x(H+a)$ and hence on the normalized
negative log success by monotonicity and repetition.

Conversely $\Re\langle w,a_S\rangle\ge V$ on $\mathcal L$ by
nearest-point optimality. Consequently
\[
 \lim_{C\to\infty}-C^{-1}\ln\Pr(Y>\sqrt C)=1/(2V).
\]
The event implies $\Re\langle g,w\rangle>\sqrt C$, giving one bound
by a scalar exponential moment. For the other integrate the Gaussian
density over $\sqrt C$ times a small ball about $(1+\delta)w/V$,
strictly feasible at level one. Its volume contributes only
$O(\ln C)$ to the log for fixed ball, and the maximum squared norm
on the undilated ball tends to $1/V$ as the radius and then $\delta$
decrease to zero.

For fixed $C>0$ split the copies into $\lfloor na_n^2/C\rfloor$
blocks with lengths $k$ differing by at most one. Both possible
lengths diverge and $\sqrt k a_n\to\sqrt C$. Each block targets
$\lceil2^{k(H+a_n)}\rceil$ with success tending to
$\Pr(Y>\sqrt C)>0$ by Theorem~\ref{a4:rank} and continuity there.
For either length $k$, choosing an LOCC protocol within $1/k$ of
the supremum changes the negative log success per block by $o(1)$
because the limit is positive.
Here $H>0$ and $H$ is below both terminal log dimensions since
otherwise a minimizing cut is flat. The product rank suffices after
deterministic reduction. The limsup cost is therefore at most
$-\log\Pr(Y>\sqrt C)/C$. For $E_x(H+a)$ repeat a block of length
$\lceil C/a^2\rceil$ indefinitely, discarding incomplete blocks.
This gives the same limsup bound after division by $a^2$ as
$a\downarrow0$. Let $C\to\infty$. Inversion by monotonicity, using
arbitrarily close upper and lower quadratic bounds, gives the rate
expansion and the necessity of zero $V$ for saturation.

For the lower rate, $H=0$ gives $M_-=1$. Otherwise let $I_{S,n}$
be the sum of $n$ independent binary surprisals from the positive
spectrum of $\rho_S$. For minimizing $S$ of variance
$v_S=\|a_S\|^2>0$,
\begin{equation}\label{a4:scalar}
 \lim_n\frac{-\ln\Pr(I_{S,n}\le n(H-a_n+o(a_n)))}{na_n^2}
 =\frac1{2v_S}.
\end{equation}
Indeed the centered natural log moment generating function is
$\Lambda(t)=v_St^2/2+O(t^3)$. Markov's inequality at $t=-a_n/v_S$
gives the upper probability bound. Tilt instead at
$t=-(1+\delta)a_n/v_S$. The tilted centered mean is
$-(1+\delta)a_n+O(a_n^2)$ and the variance stays bounded.
The sample mean lies within $\delta a_n/2$ of $-(1+\delta)a_n$
with probability tending to one since the variance of the sample mean is $O(1/n)$ and $na_n^2\to\infty$.
On this window the original density relative to the tilt is at least
$\exp(n[\Lambda(t)-|t|(1+3\delta/2)a_n])$.
Let $\delta\downarrow0$. Flat minimizing cuts have zero lower tail,
and nonminimizing cuts have exponentially small tails in $n$.

Choose $N=(n+1)2^{Cna_n^2}$ for arbitrary fixed $C>0$.
Then $\log N=o(na_n)$, even when $na_n^2=o(\log n)$.
Apply \eqref{a4:direct} and the lower high-mass comparison in
\eqref{a4:sieve}. Every nonempty chain event is contained in any
of its constituent events. By the single-cut discrepancy bound
with $v=(p+2)\log N$, failure is bounded by a constant times
\[
 N^{-1}+\sum_S\Pr(I_{S,n}\le\log M_-+O(\log N)).
\]
Equation~\eqref{a4:scalar} and then $C\to\infty$ give the desired
lower bound on its negative binary log, including $W=0$.
If $W>0$, retain on a maximizing cut the Schmidt probabilities at
least $2/M_-$, of total mass $m_0$ and count $k_0$.
The rank approximation converse gives
$(1-k_0/M_-)p_n(M_-)\le1-m_0$: each successful product Kraus map
sends the retained part to rank at most $k_0$, whereas approximating
its maximally entangled output costs at least the fraction
$1-k_0/M_-$ in squared norm. Sum over Kraus maps by trace
nonincrease. Since $k_0/M_-\le m_0/2$, failure is at least $m_0/2$.
Apply \eqref{a4:scalar} with threshold $\log M_--1$ to conclude.
\end{proof}

\begin{remark}\label{a4:flags}
Joint saturation need not come from a flat cut. For $d>1$ take
one helper with orthogonal flags and state
\[
 (2d)^{-1/2}\sum_{j=1}^d
 (|0,j\rangle_{AB}|j,+\rangle+|j,0\rangle_{AB}|j,-\rangle).
\]
Both terminal spectra are $(1/2,1/(2d),\ldots,1/(2d))$.
Transferring the second cut to $B$ gives opposite centered values
on every summand, so $V=0$ and $W=(\log d)^2/4$.
\end{remark}

\section{Scope and open questions}
The difference between the two exponents is visible already at the
repeater. A shortfall on one link can prevent delivery, whereas an
unusually large output requires enough entanglement on both links.
Proposition~\ref{a7:example} shows why the distinction persists beyond
independent links. Even after optimizing each cut separately, one can
overestimate the achievable rate.

When several cuts minimize entropy, can the logarithmic remainder in
Theorem~\ref{a4:rank} be replaced by a bounded one, as it can for a
unique minimum? The logarithmic shifts enter before the Gaussian
approximation, in the comparison of operational ranks with Schur
dimensions. A sharper central limit estimate alone would leave those
shifts in place.

Can an efficient protocol retain the precision of the full block?
For fixed dimensions and finite cost, logarithmic blocking with exact rotations gives
polynomial-size circuits with vanishing loss per copy
(Theorem~\ref{compiled}). Generating their gate descriptions in
polynomial bit time assumes fixed algebraic amplitudes and a supplied
integer block target. The resulting bound on the total loss is larger than the
logarithmic bound for the full block.

Two extensions illustrate the role of the operational assumptions.
If a catalyst need only be returned on success, the exponent determines
the finite-input success supremum at interior rates
(Theorem~\ref{catalytic}). For independent links with private helpers,
a single instrument can serve all requested ranks up to a logarithmic
shift in log rank (Theorem~\ref{a8:flow}). Both extensions retain
the maximally entangled target. The argument gives no general formula
for conversion to an arbitrary pure state.

\medskip
\appendix
\section{Proof of the single-copy formula}\label{envproof}
We use the notation of Section~\ref{a1:scaling}. We first express the
regularized exponent in terms of polynomial degrees, then evaluate
the resulting envelope on each chain and combine the chains.

\subsection{An envelope with explicit degree bounds}

Allow any nonempty finite list $\mathcal L$ of unitary identifications
$V=L_j\otimes R_j$ with dimensions $a_j,b_j$, so $a_j b_j=m$.
Use $0\le s\le\min_j\log a_j$ and append $\mathcal L$ to $G_n,d_n,c_n$
when only these left sides are tested. Write $\sigma_j(z)$ here for
the full spectrum of $\operatorname{Tr}_{R_j}zz^*$, without normalization.
For a probability vector $q$ and nonnegative vector $p$ let
$D(q\Vert p)=\sum_{q_i>0}q_i\log(q_i/p_i)$, infinite for missing support.
Define
\[
 g_{\mathcal L,s}(z)=
 \min_j\max_{H(q)\ge s}-\tfrac12 D(q\Vert\sigma_j(z)),\qquad
 U_{\mathcal L,s}=\text{greatest plurisubharmonic minorant of }g_{\mathcal L,s}.
\]
We allow the function identically $-\infty$ among plurisubharmonic
(psh) functions. The obstacle is upper semicontinuous by compactness
and lower semicontinuity of divergence, bounded above by $\log\|z\|$,
and changes by $\log|c|$ under $z\mapsto cz$ for nonzero $c$.
By Drinovec Drnov\v{s}ek and Forstneri\v{c} (2013 preprint version,
Theorem~1.1, \cite{df}),
applied to the complex vector space $V$,
\[
 U_{\mathcal L,s}(z)=\inf_{f(0)=z}\int_0^{2\pi}
 g_{\mathcal L,s}(f(e^{i\theta}))\,\frac{d\theta}{2\pi}
\]
over discs continuous on the closed disc and holomorphic inside.
This gives the same scaling law for $U$. Polynomial discs suffice by
radial shrinking followed by uniform Taylor approximation with center
fixed, using upper semicontinuity and reverse Fatou on a common compact
range. As $t\uparrow s$ the obstacles decrease to $g_{\mathcal L,s}$
by compactness. The envelopes decrease to $U_{\mathcal L,s}$ since the
decreasing limit is psh and is a minorant at $s$. At zero rate both
functions equal $\log\|z\|$.

\begin{lemma}\label{a1:transfer}
For $n\ge2m$ put
\[
 \delta_n=m/n,\qquad \Delta_n=h_2(\delta_n)+\delta_n\log m,\qquad
 \eta_n=n^{-1}\log\left(m!\binom{n+m-1}{m-1}\right),
\]
with $h_2$ binary entropy. For every unit $x$,
\begin{align}
 c_{\mathcal L,n}((s-\Delta_n)_+)-\eta_n
 &\le -2U_{\mathcal L,s}(x)\le c_{\mathcal L,n}(s),\label{a1:degree}\\
 -2U_{\mathcal L,s}(x)
 &=\sup_{\epsilon>0}\inf_{k\ge1}c_{\mathcal L,k}((s-\epsilon)_+).
 \label{a1:closure}
\end{align}
In particular for all physical cuts this is $E_x(s)$.
\end{lemma}
\begin{proof}
Suppress $\mathcal L$. Identify symmetric tensors $v$ with polynomials
$P(z)=\langle v,z^{\otimes n}\rangle$, linear in the second argument.
A symmetric $v$ belongs to $G_n(s)$ exactly when in every orthonormal
row basis on each $L_j$, every nonzero multidegree $\nu$ in the rows
$z_i\in R_j$ has $H(\nu/n)\ge s$. Indeed each weight is majorized by
its highest weight. Conversely unitary translates of the highest
weight lines span each irreducible copy. Vanishing of a polynomial
component implies vanishing of the vector component since row weight
projections preserve symmetry and pure powers span the symmetric space.

For a good unit $v$, project $z^{\otimes n}$ onto the permitted weights
in a marginal eigenbasis. With $\sigma=\sigma_j(z)$, Cauchy--Schwarz gives
\[
 |P(z)|^2\le\sum_{\nu:\,H(\nu/n)\ge s}\binom n\nu\prod_i\sigma_i^{\nu_i}
 \le(n+1)^{a_j}2^{-n\min_{H(q)\ge s}D(q\Vert\sigma)} .
\]
Apply this also to $P^k$ of degree $nk$. Symmetrization gives coefficient
norm at most one, and frequencies are averages of admissible ones in
every basis. Taking $k$th roots and passing to the limit gives
$n^{-1}\log|P|\le g_s$, hence $\le U_s$ by plurisubharmonicity.
Since the good projection preserves symmetry, maximizing at $x$
gives the right inequality of \eqref{a1:degree} for every $n$,
including the case of zero projection.

For the converse assume $U_s(x)>-\infty$. Use the psh weight
$\varphi=2n(\ln 2)U_s$ on the open unit ball. Extend $\zeta^n$ from
the line $\zeta x$ through a flag of unit balls by B{\l}ocki (2013,
Theorem~1, \cite{blocki}). Each ball is pseudoconvex inside
the cylinder with last coordinate in the unit disc, of capacity one
at zero. Each restricted weight is finite on the punctured initial disc.
By logarithmic homogeneity the initial weighted squared integral is
$\pi 2^{-2nU_s(x)}$, and each extension costs at most a factor $\pi$.
Taking the degree-$n$ Fourier coefficient under scalar rotations preserves
the restriction and cannot increase the integral by rotation invariance.
Thus a homogeneous $P$ with symmetric coefficient $v$ satisfies $P(x)=1$
by polynomial continuation and
\[
 \int_{\|z\|<1}|P(z)|^2 2^{-2nU_s(z)}\,dz\le\pi^m 2^{-2nU_s(x)} .
\]
Since $U_s(z)\le\log\|z\|$, the integrand on $r\omega$ dominates
$|P(\omega)|^2$ almost everywhere. The volume of the ball is $\pi^m/m!$,
and the normalized sphere average of $|P|^2$ equals
$\|v\|^2/\binom{n+m-1}{m-1}$ by unitary invariance and trace on the
irreducible symmetric power. Hence $\|v\|^2\le2^{n(\eta_n-2U_s(x))}$.

Fix any cut of dimensions $a,b$ and any row basis. Squared row norms
are a doubly stochastic image of the spectrum, so applying the same
map to $q$ increases entropy weakly and decreases divergence by the
log-sum inequality. Thus
\[
 U_s(z)\le\max_{H(q)\ge s}-\tfrac12D(q\Vert(\|z_i\|^2)_i).
\]
For $w\in[0,1]^a$ put $\ell(w)=\min_{H(q)\ge s}w\cdot q$.
Scale row $i$ by $2^{-Tw_i}$, $T>0$, writing $A_T$ for the map.
On the unit ball $U_s(A_Tz)\le-T\ell(w)$ since the original row masses
sum to at most one. Restrict the weighted integral to the image of the
ball, change variables and use row phase orthogonality after bounding
the weight below. Each nonzero multidegree contributes a lower bound
\[
 2^{2T(n\ell(w)-w\cdot(\nu+b\mathbf1))}
 \int_{\|z\|<1}|P_\nu(z)|^2\,dz .
\]
The term $b\mathbf1$ comes from the real Jacobian. Letting $T\to\infty$
gives $\ell(w)-w\cdot\nu/n\le m/n$. By bilinear minimax on the compact
convex cube and entropy superlevel set,
$\min_{H(q)\ge s}\|q-\nu/n\|_1/2\le\delta_n$, since maximizing
$w\cdot(q-\nu/n)$ gives total variation. Couple by matching the common
masses. Conditioning on the mismatch indicator bounds either conditional
entropy by $h_2(\delta_n)+\delta_n\log m$ since $\delta_n\le1/2$.
Therefore $H(\nu/n)\ge s-\Delta_n$ in every basis.
For $s'=(s-\Delta_n)_+$ this proves $v\in G_n(s')$ and
\[
 1=|\langle v,\Pi_{G_n(s')}x^{\otimes n}\rangle|^2
 \le 2^{n(\eta_n-2U_s(x))}d_n(s').
\]
This is the left inequality of \eqref{a1:degree}. The right inequality
and left continuity give $\ge -2U_s(x)$ for the regularization.
For fixed $\epsilon>0$ take arbitrarily large $n$ with
$\Delta_n<\epsilon$ and use the left inequality and $\eta_n\to0$
for the reverse bound. Theorem~\ref{a1:rate} identifies the physical case.
\end{proof}

\subsection{Two minimum principles}

\begin{lemma}\label{a1:min}
Let $F(z,T)$ be jointly psh with $z\in V$. In either of the following
cases $\inf_T F(z,T)$ is psh, allowing the value identically $-\infty$.
\begin{enumerate}
\item $T$ ranges over a tube with real part in an open convex polyhedral
cone and $F$ is independent of its imaginary part.
\item $T\in GL(d,\mathbb C)$ and $F(z,UT)=F(z,T)$ for unitary $U$.
\end{enumerate}
\end{lemma}
\begin{proof}
We supply the regularization and minimization argument for both domains.
First replace $F$ by $\max(F,-k)$. In the tube restrict real parts to
a bounded open polytope with closure in the cone. Smooth by averaging
$F(z+\xi,T+M)$ against a small smooth radial probability kernel in
$(\xi,M)$. In the matrix case average $F(z+\xi,T(I+M))$ instead,
with $\|M\|<1$. These averages are smooth by change of variables,
jointly psh by holomorphic pullback, and preserve the stated invariances.
For a fixed radial kernel dilated to decreasing radii they decrease
to the truncation by the spherical submean property in the perturbation
variables and upper semicontinuity.

Add $\epsilon>0$ times a nonnegative barrier. For the polytope with
defining affine inequalities $l_j(u)>0$, $u=\Re T$, use
$\|u\|^2-\sum_j\ln l_j(u)$ plus a constant. For matrices use
$\|T\|_2^2+\|T^{-1}\|_2^2$ with Hilbert--Schmidt norms.
Both are psh and proper on the respective quotient variables $u$
and $P=T^*T$. In the first case the smooth term is convex along
real lines by imaginary invariance. In the second case it is convex
along $e^{tH}T$ for Hermitian $H$, by complexifying $t$ and using
left-unitary invariance. Such paths join any two quotient points:
solve $T^*e^{2H}T=P'$ by the Hermitian logarithm. The barriers have
strictly positive second derivative on every nonconstant such path,
as follows for matrices by diagonalizing $H$ and summing squared
row and column norms with exponential weights.

Thus the perturbed minimum is attained at a unique quotient point.
The real Hessian there is positive definite since the path velocities
span the tangent space and the first derivative vanishes. The minimizer
depends smoothly on $z$ by the implicit function theorem (stationarity
already implies global minimality). Along any complex line with parameter
$\tau$ through a base point, lift the minimizing quotient value and first
jet at zero to a holomorphic affine $T(\tau)$. For real parts this
amounts to prescribing the real and imaginary parts of a slope. For
matrices write the jet as $P_0+\tau B+\bar\tau B^*$ and choose
$T_0^*T_0=P_0$, $T(\tau)=T_0+\tau C$ with $T_0^*C=B$.
The lifted quotient differs from the minimizer by $O(|\tau|^2)$.
Stationarity makes the difference of function values $O(|\tau|^4)$,
so the minimum has the same nonnegative Levi form on this line as
the holomorphic pullback. This proves plurisubharmonicity.
Decrease the barrier coefficient to zero, then the smoothing radius
to zero and the truncation floor to $-\infty$. Finally exhaust the cone
by increasing relatively compact open polytopes. Each limit commutes
with the infimum by monotonicity, and decreasing limits preserve the
assertion.
\end{proof}

\subsection{Evaluation on one ordered chain}

\begin{proposition}\label{a1:ordered}
For each chain and $z\in V$,
\[
 U_{\mathcal C,s}(z)=
 \inf_{T_i\in GL(L_i)}
 \left(\log\|T_h\cdots T_0z\|-\sum_i\ell_s(T_i)\right).
\]
The infimum is unchanged with positive definite factors.
\end{proposition}
\begin{proof}
Call the right side $W(z)$. To bound it below, take a symmetric unit
coefficient $v\in G_{\mathcal C,n}(s)$. Apply
$(T_i^{-*})^{\otimes n}$, where $T_i^{-*}=(T_i^*)^{-1}$, in increasing
order of $i$. Before step $i$ the vector remains high on $L_i$:
all preceding maps act identically on copies within $L_i$ and commute
with its permutations. On that high space the step has norm at most
$2^{-n\ell_s(T_i)}$ by singular decomposition and the row weight
inequality proved in Lemma~\ref{a1:transfer}. Pairing the transformed
coefficient with $(T_h\cdots T_0x)^{\otimes n}$ preserves the original
pairing. Maximization gives
\[
 \tfrac1{2n}\log d_{\mathcal C,n}(s)
 \le \log\|T_h\cdots T_0x\|-\sum_i\ell_s(T_i).
\]
For each fixed tuple apply this at $s'=(s-\epsilon)_+$ and take
the supremum over $n$ on the left, giving
$-\tfrac12\inf_n c_{\mathcal C,n}(s')$. Now let $\epsilon\downarrow0$
and use \eqref{a1:closure}. Compactness of the probability simplex gives
$\ell_{(s-\epsilon)_+}(T)\uparrow\ell_s(T)$ as $\epsilon\downarrow0$.
Thus $U_{\mathcal C,s}\le W$ by homogeneity, including zero directly.

For the opposite direction start at $\log\|z\|$ and successively,
from the largest to the smallest prefix, replace $f$ by
\[
 z\longmapsto\inf_{T\in GL(L)}\big(f(Tz)-\ell_s(T)\big).
\]
At each step $f$ is psh and invariant under unitaries of the current
prefix. Indeed the replacement retains that invariance by absorbing
right unitary factors and hence also retains all smaller prefix
invariances. To justify the psh assertion, for $d=\dim L$ rearrangement
and telescoping give
\[
 -\ell_s(T)=
 \max_{\substack{H(q)\ge s\\ q_1\ge\cdots\ge q_d}}
 \sum_{k=1}^d(q_k-q_{k+1})
 \log\|\textstyle\bigwedge^k T^{-1}\|_{\rm op},\qquad q_{d+1}=0 .
\]
Each summand with its nonnegative coefficient is psh by holomorphy
and the log norm submean inequality (use a supporting linear functional
at the center). The maximum is continuous by compactness, hence psh.
The integrand is jointly psh and left-unitary invariant in $T$.
Lemma~\ref{a1:min} applies and polar decomposition permits positive
definite $T$ at each replacement. Unfolding gives precisely $W$.

For any single prefix set the other factors equal to identity and take
$T$ diagonal in a marginal eigenbasis, with entries $2^{w_i}$.
Writing $\sigma$ for that marginal spectrum at $z\ne0$ gives
\[
 W(z)\le
 \inf_{w\in\mathbb R^d}
 \left(\tfrac12\log\sum_i\sigma_i2^{2w_i}
       -\min_{H(q)\ge s}q\cdot w\right)
 =\max_{H(q)\ge s}-\tfrac12D(q\Vert\sigma).
\]
Indeed exchange the infimum and maximum by convex minimax with compact
convex $q$ domain. For fixed $q$ the log-sum inequality gives the lower
bound and $2^{2w_i}=q_i/\sigma_i$ on the support, sending unused
positive-mass coordinates to zero, gives equality in the limit.
Mass outside the support yields $-\infty$ by increasing the corresponding
$w_i$. This proves $W\le g_{\mathcal C,s}$, also at zero, so $W$ is an
admissible minorant.
\end{proof}

\subsection{Gluing the chains}

\begin{proof}[Proof of Theorem~\ref{a1:chain}]
It remains to prove
\[
 U_{\mathrm{all},s}(x)=\min_{\mathcal C}U_{\mathcal C,s}(x).
\]
The upper bound follows by inclusion of the obstacles. At $s=0$
both sides vanish. Fix $s>0$. At degree $n$ let $H_S$ assign the
scalar $H(\lambda/n)$ to each Schur label on $AS$, extended by
identity on the complement. For every unit vector $y$ invariant under
synchronous permutations,
\[
 \left|n^{-1}H(\rho_{AS}(y))-\langle y,H_S y\rangle\right|
 \le b_n=O_m(\log(n+1)/n),
\]
where $H$ on density matrices denotes von Neumann entropy.
Indeed the marginal commutes with the permutations, so its blocks
are a probability distribution over labels with conditional states
on multiplicity spaces tensored with maximally mixed Specht factors.
The label entropy and log multiplicity dimensions are $O_m(\log(n+1))$,
and the log Specht dimensions differ from $nH(\lambda/n)$ by at most
that order by Theorem~\ref{a1:block}. Choose $b_n\ge0$ uniformly and put
\[
 \kappa_S=2b_n|S|(h-|S|),\qquad K_S=H_S+\kappa_S I,\qquad
 \kappa=\max_S\kappa_S.
\]
For distinct $i,j\notin S$, abbreviating $S\cup\{i\}$ by $Si$, we have
\begin{equation}\label{a1:ssa}
 \langle y,(K_{Si}+K_{Sj}-K_S-K_{Sij})y\rangle\ge0 .
\end{equation}
Indeed strong subadditivity on $i,AS,j$ (see Ruskai, 2002, Eq.~(3)
and Section~4, \cite{ruskai}) gives a lower bound $-4b_n$ before correction,
and the scalar second difference contributes $4b_n$.

Take $n$ large enough that $t=s-\Delta_n>\kappa$. Let $u_B=0$,
$u_A>0$ and $0<u_i<u_A$ for the helpers. Sort in decreasing order
from $A$ to $B$ to obtain a chain, identifying its prefixes with their
helper sets $S$. Let $g_S$ be the potential drop after $AS$.
For $u$ the real parts of complex variables on this tube define
\[
 W_n(z,u)=\frac1{2n}\log
 \left\|2^{(n/2)\sum_{S\in\mathcal C}g_S(K_S-tI)}z^{\otimes n}\right\|^2.
\]
Inside each ordering chamber this is jointly psh. The operators commute
along a chain, so using complex drops in place of real drops gives
a holomorphic vector with the same norm. At ties the intervening drops
vanish, giving a continuous function away from $z=0$ independent of
tie breaking.

At a simple wall take $u_i=v+\tau$, $u_j=v-\tau$ with all other
potentials fixed and $S$ the helpers strictly above the pair. Let $y$
be the normalized vector in the norm at $\tau=0$. It is invariant
under synchronous permutations. All affected operators on either side
commute with the common wall exponential. For $\tau>0$ the three drop
derivatives are $-1,2,-1$, hence the right derivative at zero is
$\langle y,(-K_S+2K_{Si}-K_{Sij})y\rangle/2$.
The left derivative is the negative of this expression with $i,j$
exchanged. Their difference is nonnegative by \eqref{a1:ssa}.
This proves joint plurisubharmonicity across the walls. More explicitly,
integration by parts on the finitely many chambers gives ordinary
interior Levi forms and a face measure proportional to the jump in
normal derivative times the outer product of the complex normal with
its adjoint. Continuity cancels first-order boundary terms and makes
the tangential derivatives agree. Intersections of faces have zero
face measure, so no additional terms occur. The positive distributional
Levi form implies the submean inequality by local smoothing and
continuity. At $z=0$ the value is $-\infty$ and locally
$W_n\le\log\|z\|+O(1)$, so the submean inequality there is automatic.

By Lemma~\ref{a1:min}, $V_n(z)=\inf_u W_n(z,u)$ is psh.
Continuity permits finite boundary potentials in this infimum.
We now compare it directly to a slightly relaxed obstacle.
For any cut $AS$ take a single drop $\alpha\ge0$ there, setting all
potentials on $AS$ to $\alpha$ and all others to zero.
Write $\sigma$ for the decreasing marginal spectrum at $z\ne0$.
The mass of label $\lambda$ in $z^{\otimes n}$ is
$f^\lambda s_\lambda(\sigma)$ by tracing the tensor power of the
marginal on that isotype, with $s_\lambda$ the Schur character.
Each weight monomial is bounded by $\prod_i\sigma_i^{\lambda_i}$
by dominance, rearrangement and continuity at zero entries.
The number of monomials with multiplicities is the polynomially
bounded general linear dimension. Using $f^\lambda\le2^{nH(\lambda/n)}$
and summing over the polynomially many labels gives a common polynomial
$P_n\ge1$ independent of $\alpha,z,S$ such that
\[
 V_n(z)\le \frac{\log P_n}{2n}
 +\frac12\max_q\{-D(q\Vert\sigma)+\alpha(H(q)-(t-\kappa))\}.
\]
Here $\kappa_S\le\kappa$ was absorbed into the threshold before
minimization. Restrict $q$ to the simplex supported on $\sigma$ and
minimize over $0\le\alpha\le M$. Compact convex minimax subtracts
$M(t-\kappa-H(q))_+$ from $-D(q\Vert\sigma)$ inside the maximum.
Letting $M\to\infty$ gives the entropy constrained maximum by compactness,
including $-\infty$ for an empty feasible set. Since this works for
every cut and at zero directly,
\[
 V_n-\frac{\log P_n}{2n}\le U_{\mathrm{all},t-\kappa}.
\]

Conversely for each potential the joint high space of its own chain
at threshold $t$ is a sum of simultaneous eigenspaces on which the
exponential has eigenvalues at least one. Thus
\[
 V_n(x)\ge \min_{\mathcal C}\frac1{2n}\log d_{\mathcal C,n}(t)
 \ge\min_{\mathcal C}U_{\mathcal C,s}(x)-\frac{\eta_n}{2}
\]
by Lemma~\ref{a1:transfer}. Combining the two inequalities and letting
$n\to\infty$ proves the missing bound by left continuity of the full
envelope, since $t-\kappa\to s$ from below. This argument keeps the
chain threshold in the envelope fixed even at $s=D$ and requires
no finite value assumption. Equations~\eqref{a1:closure} and
Proposition~\ref{a1:ordered} now give \eqref{a1:formula}, and
Theorem~\ref{a1:rate} gives the budget assertion.
\end{proof}

\section{Path spectral points and the need for an entire chain}
\label{a7:section}

We now derive a dual form of Theorem~\ref{a1:chain} and use it to
prove Proposition~\ref{a7:example}. We retain the closed rate convention
of Section~\ref{a1:core}.

A path lists \(A\), the helpers in some order, and \(B\). Its edges give
the chain \(\mathcal C\) of prefixes ending before \(B\).

\begin{definition}\label{a7:cost}
On a tree, place each party at one vertex and require that each edge
separate two nonempty sets of parties. Give its edges probability weights
\(\theta_e\), contracting edges of weight zero. For \(t>0\) put
\[
 p=\frac{2t}{1+t},\qquad \alpha=\frac p2,\qquad
 r_e=\frac{2t}{\theta_e},\qquad
 \frac1p=\frac12+\sum_e\frac1{r_e}.
\]
Root the tree at \(o\). Give each edge a finite index space. A nonroot
tensor \(M_v\) maps the parent index \(e(v)\) to the physical space at
\(v\) tensored with its child indices. The root tensor is a vector.
Sum products of entries over matching indices, without conjugation,
to define the contraction. Set
\[
 N_{\mathcal T,\theta,t}(x)=
 \inf_{\operatorname{contract}(M)=x}
 \|M_o\|_2\prod_{v\ne o}\|M_v\|_{S_{r_{e(v)}}}.
\]
Here \(\|M\|_{S_a}=(\sum_j\sigma_j(M)^a)^{1/a}\) for every \(a>0\),
and \(S_\infty\) denotes operator norm.
\end{definition}

\begin{theorem}\label{a7:dual}
The infimum is attained and independent of the root.
The function \(N^p\) is a pure-state LOCC spectral point of order
\(\alpha\). For the path family,
\begin{align}
 F_x(t)&=\sup_{0\le s\le D}\{s-tE_x(s)\}
 =\min_{\mathcal C,\theta}2t\log N_{\mathcal C,\theta,t}(x),
 \qquad t>0,\label{a7:price}\\
 R^*(r)&=\inf_{t>0}\{F_x(t)+tr\},\qquad 0\le r<\infty.\label{a7:rate}
\end{align}
In particular the right side uses only spectral points normalized by
\(\log N^p/(1-\alpha)=1\) on a Bell pair between the terminals.
\end{theorem}

\subsection{Optimal tree representations}

\begin{proof}[Proof of the tree assertions in Theorem~\ref{a7:dual}]
Assume \(x\ne0\). Full subtree spaces as indices and identity maps
below the root give a representation. On cutting an edge the flattening
is \(UV^{\mathsf T}\), with columns given by the two component tensors.
If either map has a kernel, use a unitary basis change and its conjugate
at the opposite end to put zero columns last on that side. Delete those
indices on both sides. The two node costs cannot increase under these
compressions. Iteration stops with injective maps on both sides of every
edge, so each index dimension equals the corresponding Schmidt rank.
Call such representations minimal. Normalize every nonroot cost to one
by passing scalars to the root. A minimizing sequence now has bounded
entries and fixed dimensions, so compactness gives a minimum, positive
since the contraction is nonzero.

To move the root across \(e\), freeze all other nodes and fix the
contraction of the adjacent pair as a matrix \(M\) between their
remaining indices. For \(1/a=1/2+1/r_e\),
\[
 \inf_{UV=M}\|U\|_{S_2}\|V\|_{S_{r_e}}=\|M\|_{S_a}.
\]
Indeed exterior powers bound each initial product of singular values
of \(UV\) by the corresponding product for \(U,V\). Weak majorization
of the logarithms followed by the increasing convex exponential
and scalar H\"older with exponents \(2/a,r_e/a\) gives the lower
bound (discard zero singular values of the product). Split the singular
values of \(M\) into powers \(a/2,a/r_e\) for equality. Exchanging
the exponents leaves the answer unchanged. Also, a zero edge may be
retained with \(r_e=\infty\). Composing its map into the parent costs
at most the product by the singular value ideal inequality, and splitting
off an identity reverses this operation.

All minimal representations are related by invertible changes of index.
Indeed the columns on each subtree side are bases for the same flattening
range. Match these bases simultaneously, using inverse changes at the
parent, since internal changes cancel. Injectivity of the tensor product
of the child maps then identifies the individual nodes, including the root.

For a node of exponent \(a\) (the root is a column of exponent two)
define its row and column densities by
\[
 \frac{(MM^*)^{a/2}}{\operatorname{tr}(M^*M)^{a/2}},
 \qquad
 \frac{(M^*M)^{a/2}}{\operatorname{tr}(M^*M)^{a/2}}.
\]
We claim that a minimal representation with positive edge weights is
optimal precisely when on every edge the child's column density equals
the parent's row density reduced to that index. In matrix notation the
child changes to \(M2^{uH}\) and the parent changes by left multiplication
by \(2^{-uH}\) on that row index, with \(H=H^*\).
Differentiating the log cost at zero gives the trace pairing of \(H\)
with the stated difference. Indeed the derivative of the trace of a
power on the positive spectrum is the trace against the scalar derivative,
and zero eigenvalues stay zero along these constant-rank paths.
This proves necessity.

For sufficiency, polar decomposition reduces arbitrary simultaneous
changes, up to final unitaries, to these paths with one generator per
edge. Each node varies as \(2^{uH}M2^{uK}\) with Hermitian generators.
The log of each product of the largest \(k\) nonzero singular values
is convex in \(u\), by the three-lines inequality on the \(k\)th exterior
power (imaginary shifts are unitary). Weak majorization of log singular
values and convexity of log-sum-exp give convexity of every log cost.
Thus zero first variation suffices. We call this condition balance.

Tensor products of balanced minimal representations remain minimal by
multiplication of edge ranks, and balanced since densities tensor.
This proves multiplicativity. For the partywise direct sum of two
nonzero inputs with minima \(c_1,c_2\), take direct sums of index spaces
and retain just the two matching blocks at every vertex. The representation
is minimal since both sides of every edge distinguish the blocks.
Put \(C=(c_1^p+c_2^p)^{1/p}\), \(w_j=c_j^p/C^p\), and choose positive
\(b_v\) with product \(C\). Rescale block \(j\) at each node of exponent
\(a_v\) to cost \(b_v w_j^{1/a_v}\). The multipliers for each block
multiply to one. Each nonroot matrix has orthogonal row and column
blocks since every leaf carries a party. At the root, tracing down to
one child index kills cross terms because another index or a physical
party distinguishes the blocks. Thus all densities in the balance
equations have matching weights \(w_j\), and the minimum is \(C\).

Local isometries preserve the cost by applying the isometry and then
its contractive adjoint, which also handles zero summands. Rooting at
a measuring party gives \(\sum_j N(K_jx)^2\le N(x)^2\) for a local
instrument with \(\sum_j K_j^*K_j=I\), by applying it to an optimal
root vector. Product tensors have cost their Hilbert norm by rank one.
These facts verify Jensen and Vrana (2018, Theorem~3.1,
\cite{jv}) for \(N^p\).
For a normalized rank-\(d\) maximally entangled pair, root at one endpoint,
carry identities of size \(d\) along the connecting path, and use the
normalized pair at the root with all spectator factors of norm one.
This is balanced with uniform densities along the path, so
\(2t\log N=\sum_{e\text{ on path}}\theta_e\log d\).
\end{proof}

\subsection{Schur moments on a tree}
For paths we root at $B$. On the symmetric input both sides of
each cut have identical labels by Specht orthogonality. Hence
a full chain has zero joint mass above either terminal log dimension.

Orient each cut toward its subtree side \(L_e\), of dimension \(d_e\).
For a vector of thresholds \(0\le s_e\le\log d_e\), let
\(d_{\mathcal T,n}(\mathbf s)\) denote the squared projection of
\(x^{\otimes n}\) onto the intersection of the Schur subspaces with
\(H(\lambda_e/n)\ge s_e\). The common-threshold quantity for \emph{all}
separating cuts is denoted by \(d_n(s)\).
Nested or disjoint sides have commuting projectors: a permutation on
the larger side conjugates the smaller permutation average with character
weights to itself. Write \(p_\lambda\) for the squared masses of the joint
labels and \(H_{\lambda,e}=H(\lambda_e/n)\).

\begin{lemma}\label{a7:moment}
For any fixed weights, including zeros,
\[
 \lim_{n\to\infty}\frac tn\log
 \sum_\lambda p_\lambda\,2^{n\theta\cdot H_\lambda/t}
 =2t\log N_{\mathcal T,\theta,t}(x).
\]
This evaluates the commuting specialization of the logarithmic
upper functional of Bug\'ar and Vrana
(2022, Example~4.10, equation~(121), \cite{bv}).
\end{lemma}

\begin{proof}
We detail the use of the envelope and ordered scaling results for
independent thresholds. Write \(U_{\mathbf s}\) for the greatest
plurisubharmonic minorant of the minimum over \(e\) of
\[
 \max_{H(q)\ge s_e}-\tfrac12 D(q\Vert \operatorname{spec}\rho_{L_e}(z)),
 \qquad \rho_{L_e}(z)=\operatorname{Tr}_{L_e^c}|z\rangle\langle z|
\]
with unnormalized marginal. Put \(J(\mathbf s)=-2U_{\mathbf s}(x)\).
The envelope inequalities give, with \(c_n=-n^{-1}\log d_{\mathcal T,n}\),
\[
 c_n((\mathbf s-\Delta_n\mathbf1)_+)-\eta_n
 \le J(\mathbf s)\le c_n(\mathbf s).
\]
Indeed in the polynomial upper bound, powers preserve each separate
row entropy lower bound by concavity. In the extension argument the
same weight \(2^{-2nU_{\mathbf s}}\) bounds the integral, and shrinking
rows for edge \(e\) uses only its own obstacle. Each normalized row
weight lies within total variation \(m/n\) of a law of entropy at least
\(s_e\), where \(m\) is the total physical dimension. Thus the same
\(\Delta_n=h_2(m/n)+(m/n)\log m\) and
\(\eta_n=n^{-1}\log(m!\binom{n+m-1}{m-1})\) work for \(n\ge2m\).
Each label mass is bounded by the good mass at its entropy vector.
Conversely the shifted good event contributes at least its mass times
\(2^{n(\theta\cdot\mathbf s-\Delta_n)/t}\). Since the number of labels
is polynomial, the limit on the left equals
\begin{equation}\label{a7:box}
 \sup_{\mathbf s}\{\theta\cdot\mathbf s-tJ(\mathbf s)\}.
\end{equation}

For clarity, the ordered scaling identity here is
\[
 U_{\mathbf s}(z)=
 \inf_{T_e\in\mathrm{GL}(L_e)}
 \left(\log\|T_{\rm total}z\|-\sum_e\ell_{s_e}(T_e)\right),
 \qquad
 \ell_b(T)=\min_{H(q)\ge b}\langle q,\log\sigma(T)\rangle ,
\]
where \(\mathrm{GL}(L_e)\) acts on the space of the indicated parties
and descendants act first. Indeed, on a good coefficient vector apply
inverse adjoints in the same order. Earlier operations are inside the
current side or disjoint and preserve its label. On that label the
operator norm of the inverse adjoint tensor power is at most
\(2^{-n\ell_{s_e}(T_e)}\) by weight majorization. Pairing against the
transformed input, using the shifted envelope bound and then continuity
of \(\ell_b\) gives the inequality from left to right. Conversely,
starting at log norm, adjoin the infima in reverse order. The function
before each step is invariant under unitaries on the new side, since
disjoint factors commute and the first ancestor absorbs the unitary
on the right. The matrix minimum principle of the ordered scaling
proof applies: the integrand is left-unitary invariant in \(T\) and
jointly plurisubharmonic, since \(-\ell_b(T)\) is the maximum over
decreasing feasible \(q\) of
\(\sum_k(q_k-q_{k+1})\log\|\bigwedge^k T^{-1}\|_{\rm op}\),
with a terminal zero. The resulting minorant lies below each obstacle
by keeping only that factor and optimizing diagonal scalings in the
marginal eigenbasis, as in the single-cut identity. This proves equality.

Write \(G_v=T_{e(v)}B_v\) recursively at nonroot nodes, where
\(B_v=I_{\rm phys}\otimes\bigotimes_{w\text{ child of }v}G_w\),
also defined at the root. Then \(T_{\rm total}=B_o\) and
\(T_{e(v)}^{-1}=B_vG_v^{-1}\).
In \eqref{a7:box} the objective before taking the infimum is
\[
 \theta\cdot\mathbf s+2t\log\|B_ox\|
 -2t\sum_e\ell_{s_e}(T_e).
\]
It is continuous concave in the thresholds by mixing feasible laws
and compactness (mix with the uniform law for right continuity).
It is convex along \(G_v(u)=2^{uH_v}G_v(0)\) by the exterior-power
argument above on inverse ratios and the root. Independent left
unitaries on the \(G_v\)'s do not change it, so polar decomposition
joins any two tuples modulo this invariance.

These facts suffice to exchange supremum and infimum. For any level
strictly above the supremum of infima, compactness gives finitely many
tuples whose strict sublevel sets cover the box. The vectors of their
objective values, enlarged downwards coordinatewise over all thresholds,
form a closed convex set by concavity and compactness. Separating the
constant level vector from this set gives nonnegative weights summing
to one whose average objective is strictly below the level everywhere.
Successive path interpolations give one tuple bounded above by that
average simultaneously on the box. The reverse inequality is automatic.

Maximizing separately now gives, by the entropy variational formula,
\[
 \max_q\{\theta_e H(q)+2t\langle q,\log\sigma(T_e^{-1})\rangle\}
 =2t\log\|T_e^{-1}\|_{S_{2t/\theta_e}},
\]
with the maximum coordinate at zero weight. The maps \(B_vG_v^{-1}\)
and root \(B_ox\) contract to \(x\). Conversely take a minimal
representation, retaining zero edges at infinite exponent. Extend
each subtree map to an invertible \(G_v^{-1}\) as follows. Once the
child maps have been extended, pad the original node by zero rows in
the added child coordinates. Its original columns are independent by
subtree injectivity. Complete them to an invertible square matrix
\(M_v'\) by arbitrarily small extra columns, and put
\(G_v^{-1}=B_v^{-1}M_v'\). The original subtree columns remain exact.
At the root the original vector padded with zeros therefore equals
\(B_ox\). Taking the extra columns to zero proves equality of infima.
\end{proof}

\subsection{Optimizing over paths}

\begin{proof}[Proof of \eqref{a7:price} and \eqref{a7:rate}]
For a nonempty chain, including a subchain, write
\(E_{\mathcal C}(s)=J(s\mathbf1)\) up to the smallest log side
dimension and extend by infinity above it. This is the exponent for
the chain test. It is closed, convex, nondecreasing and zero at zero.
Indeed the scaling formula makes \(J\) a supremum of continuous convex
functions of the thresholds, and the envelope gives nonnegativity.
Write \(F_{\mathcal C}(t)=\sup_{s\ge0}(s-tE_{\mathcal C}(s))\).
Minimizing \eqref{a7:box} over the weight simplex gives
\begin{equation}\label{a7:fixed}
 \min_\theta 2t\log N_{\mathcal C,\theta,t}(x)
 =\sup_{\mathbf s}\{\min_e s_e-tJ(\mathbf s)\}=F_{\mathcal C}(t).
\end{equation}
Indeed the downward closure of
\(\{\mathbf s-tJ(\mathbf s)\mathbf1:J(\mathbf s)<\infty\}\)
is convex and closed by compactness of the box and lower semicontinuity.
Separate a constant vector strictly above the right-hand supremum as
before. The minimum exists by lower semicontinuity on the simplex,
and reducing thresholds to their minimum proves the last equality.
A subchain is represented by weights supported on its edges, by
contraction. For full chains \(E_{\mathcal C}(s)=\infty\) above \(D\)
by the two endpoint ranks.

We next prove joint convexity across different orders. Give the
vertices potentials \(u_A=1,u_B=0\) and \(u_j\in[0,1]\) for helpers.
Sort in descending order and let \(\theta\) be consecutive drops.
Write \(L(t,u)=2t\log N_{\mathcal C,\theta,t}(x)\), well defined at
ties by contraction. On \(n\) copies let \(H_S\) assign the label
entropy to the cut \(AS\) for a helper subset \(S\). On any unit vector
\(y\) invariant under simultaneous permutations,
\[
 |\langle H_S\rangle_y-n^{-1}H(\rho_{AS}(y))|\le b_n,
 \qquad b_n=O(\log(n+1)/n).
\]
Indeed the marginal commutes with permutations, hence has maximally
mixed Specht factors with log dimensions \(nH(\lambda/n)+O(\log(n+1))\)
by the hook formula, while multiplicity dimensions and label counts
are polynomial. Set \(K_S=H_S+2b_n|S|(h-|S|)I\).
Strong subadditivity gives
\[
 \langle K_{Si}+K_{Sj}-K_S-K_{Sij}\rangle_y\ge0
\]
for distinct new helpers, since the correction contributes \(4b_n\).
Here \(Si\) means \(S\cup\{i\}\).

Replace the entropies in the finite sum of Lemma~\ref{a7:moment}
by the eigenvalues of \(K_S\). The resulting scaled log is jointly
convex within each order by the perspective of log-sum-exp.
It agrees across ties since the changing term has zero drop.
Along \(u_i=v+w,u_j=v-w\) at a simple tie, the right derivative
minus the left derivative is twice the preceding expectation, with
\(y\) proportional to
\(2^{(n/2t)\sum_S\theta_S K_S}x^{\otimes n}\) at the tie.
Indeed the three varying drops have derivatives \((-1,2,-1)\)
on the right and \((1,-2,1)\) on the left with the middle cut
exchanged. The common operators commute with either middle cut, and
\(y\) is permutation invariant. Tangential derivatives agree, so
restriction to any transverse line has nonnegative derivative jumps.
Approximation by generic segments handles multiple ties and boundary
points. The correction vanishes uniformly, hence the pointwise limit
\(L\) is jointly convex.

It follows that \(B(t)=\min_u L(t,u)=\min_{\mathcal C}F_{\mathcal C}(t)\)
is convex by partial minimization. It is nonincreasing and in \([0,D]\).
For any closed convex nondecreasing cost \(E\) here, with bounded
effective domain and \(E(0)=0\), its support \(F\) recovers
\(E(s)=\sup_{t>0}(s-F(t))/t\) for \(s\ge0\).
Indeed extend the cost by zero to negative rates and use epigraph
separation: negative conjugate slopes have infinite conjugate,
positive slopes are \(1/t\), and slope zero follows by a limit since
\(F(t)\) is bounded. By the chain formula for the full joint remainder
\(d_n(s)\), \(E_x(s)=\max_{\mathcal C}E_{\mathcal C}(s)\), whence
\[
 E_x(s)=\sup_{t>0}(s-B(t))/t .
\]
At a positive \(t\) choose a supporting slope \(-r\le0\) of \(B\).
Then \(s=B(t)+tr\) belongs to \([0,D]\) by taking prices down to
zero in the supporting inequality. That inequality gives \(E_x(s)\le r\),
so \(F_x(t)\ge B(t)\). The reverse bound follows from each chain.
Finally \(E_x(s)\le r\) is equivalent to \(s\le F_x(t)+tr\) for all
positive \(t\), proving \eqref{a7:rate}. The same inversion applies to
each chain with its own rate domain.
\end{proof}

\subsection{A quantitative four-qubit separation}

\begin{proof}[Proof of Proposition~\ref{a7:example}]
The columns of \(K\) are stochastic and \(Kq=q\).
In lexicographic order \(80Q=(49,7,4,4,7,1,4,4)\), giving the stated
normalization and \(D(Q\Vert P)=r\). The bit labels are recovered
from the physical string. Write \(W_i\) for the three single-bit
marginals of any path law \(W\). In the chamber \(u_C\ge u_D\) we claim
\begin{equation}\label{a7:classical}
 L(t,u)=\max_W\left\{\sum_{i=1}^3\theta_i H(W_i)-tD(W\Vert P)\right\},
 \qquad
 \theta=(1-u_C,u_C-u_D,u_D).
\end{equation}

First take positive weights. The unique maximizing law \(W\) has full
support: mixing with the positive \(P\) at a missing atom gains a term
of order \(\epsilon\log(1/\epsilon)\) in joint entropy, while concavity
bounds any marginal entropy loss by \(O(\epsilon)\).
Stationarity on the simplex yields
\[
 P(a,b,c)=W(a,b,c)\prod_i W_i(j_i)^{\theta_i/t}/Z_W,
 \qquad (j_1,j_2,j_3)=(a,b,c),
\]
where \(Z_W\) normalizes the right side. Consequently \(W\) is Markov
along the path: the factors modifying \(Q\) depend only on individual
bits, so \(a,c\) are conditionally independent given \(b\).
Write \(W=W_3(c)W(b\mid c)W(a\mid b)\) and
\(m_i(j)=W_i(j)^{\theta_i/(2t)}\).
Root at \(B\) and take the following columns at \(A,C,D\), respectively,
and vector at \(B\):
\begin{align*}
 M_A|a\rangle&=m_1(a)|a\rangle,\\
 M_C|b\rangle&=m_2(b)\sum_a\sqrt{W(a\mid b)}|a,a\oplus b\rangle,\\
 M_D|c\rangle&=m_3(c)\sum_b\sqrt{W(b\mid c)}|b,b\oplus c\rangle,\\
 M_B&=\sum_c\sqrt{W_3(c)/Z_W}|c,c\rangle .
\end{align*}
Their contraction is \(x\). At each bond the two labels have disjoint
nonempty supports on either side, since the endpoint and successive
differences recover the label. Thus the representation is minimal.
Columns at each nonroot node are orthogonal with lengths \(m_i(j)\),
so the column densities are diagonal with laws \(W_i\).
The corresponding parent reductions have the same diagonals by the
conditional laws, with off-diagonals zero since the difference register
distinguishes child labels within each column. The root gives \(W_3\)
directly. Balance proves optimality. Each nonroot cost is one and
the root cost is \(Z_W^{-1/2}\). Substitution into the objective at
\(W\) gives \(-t\log Z_W\), proving \eqref{a7:classical}.
Both sides extend continuously to zero weights: on the left
\eqref{a7:box} is a supremum of affine functions with uniformly bounded
slopes, and on the right all bit entropies are bounded.

At \(t_0=1/3\), \(u^0=(2/3,1/3)\) in coordinates \(C,D\), the law
\(Q\) satisfies the stationarity equation, hence maximizes by concavity.
Throughout this chamber \(Q\) gives the lower bound
\(L(t,u)+tr\ge s_0\), with equality at \((t_0,u^0)\).
Joint convexity extends this local minimum to the whole domain.
Equations \eqref{a7:price}--\eqref{a7:rate} give \(R^*(r)=s_0\),
and the supporting price \(t_0\) forces \(E_x(s_0)\ge r\), hence equality.

We give a uniform gap to avoid any assumption of attainment at a
positive price for a restricted test. Consider a point \((t,u)\)
in the opposite chamber or on a face of the original chamber where
one weight vanishes. If \(t\ge5/4\), then \(L\ge0\) by the Schur moment formula and
\[
  2^{20(5r/4-s_0)}=Z^{25}(5^5/4^4)^{11}>2,
\]
so the gap exceeds \(1/20\). Otherwise set
\((t',u')=\tfrac34(t_0,u^0)+\tfrac14(t,u)\).
Then \(t'<9/16\), and the drops in the original order are
\(\theta'=(1,1,1)/4+(1-u_C,u_C-u_D,u_D)/4\).
They are nonnegative and sum to one. Choose indices \(i,j\)
of a largest and a smallest drop. Since \(\theta'_j\le1/4\),
we have \(\theta'_i\ge3/8\).

Let \(e_k\) denote the triple with only bit \(k\) set. Evaluate
the objective of \eqref{a7:classical} at \((t',u')\) on
\(W_z=Q+z(\delta_{e_i}-\delta_{e_j})\), calling the result \(f(z)\).
Both atoms have mass at least \(1/20\) under \(Q\) and the same
ratio \(Q/P\). Thus \(f(0)=s_0-t'r\) and
\(f'(0)=2(\theta'_i-\theta'_j)\ge1/4\).
For \(0\le z\le1/180\), each varying binary marginal has
probabilities at least \(35/180\) and \(143/180\), respectively.
As \(\theta'_i+\theta'_j\le1\), differentiation gives
\[
 -f''(z)\le (\log_2 e)
 \left[\frac{180}{35}+\frac{180}{143}
       +\frac9{16}\left(20+\frac{45}{2}\right)\right]<45 .
\]
Here \(\log_2 e<29/20\) follows from the first two terms of
the series for \(\ln 2=2\operatorname{arctanh}(1/3)\).
Taylor's inequality now gives
\[
 L(t',u')+t'r-s_0\ge f(1/180)-f(0)
 \ge \frac1{720}-\frac{45}{2\cdot180^2}=\frac1{1440}.
\]
Joint convexity and equality at \((t_0,u^0)\) give a gap of at
least \(1/360\) at \((t,u)\).
By \eqref{a7:fixed} and inversion this proves the
restricted rate bounds. Finally convexity of each restricted cost
and its value zero at zero give
\(E_{\mathcal C}(s_0)\le r s_0/(s_0+1/360)<r\).
\end{proof}

\section{Chain inclusion--exclusion for crossing projections}
\label{a3:section}

Let $x$ be a unit vector on finite-dimensional systems $A,B$ and a set
$J$ of $h$ separate helpers. Dimensions and $h$ are fixed. We group $n$
copies locally and write $AS$ for $A$ together with $S\subseteq J$.
All logarithms are binary. Write $\Pi_{S,\lambda}$ for the Schur--Weyl
isotypic projection on $(AS)^{\otimes n}$, extended by the identity,
and set
\[
 f_S=\sum_\lambda f^\lambda\Pi_{S,\lambda},\qquad
 f^\lambda=\dim[\lambda],\qquad
 B_S(s)=\sum_{H(\lambda/n)<s}\Pi_{S,\lambda}.
\]
Here $[\lambda]$ is the Specht module and $H$ denotes entropy.
The joint residual $d_n(s)$ is the squared norm of the projection of
$x^{\otimes n}$ onto $\bigcap_S\ker B_S(s)$. We study this mass directly
at the fluctuation scale, without passing through the success exponent
$E_x(s)$.

For $N\ge n+1$ fix $p\ge1$ so that on every cut the number of labels
and each multiplicity of $[\lambda]$ are at most $N^p$, and
\begin{equation}\label{a3:dimension}
 0\le nH(\lambda/n)-\log f^\lambda\le p\log(n+1).
\end{equation}
Indeed, the row count is bounded by the local cut dimension $l$,
the multiplicities are polynomial by the Weyl dimension formula,
and the tableau count lies between $n!/\prod_i(\lambda_i+l-i)!$
and $n!/\prod_i\lambda_i!$ by the hook formula and row ordering.
The multinomial coefficient lies between
$(n+1)^{-l}2^{nH(\lambda/n)}$ and $2^{nH(\lambda/n)}$
by considering the modal type under $\lambda/n$.
Nested labels commute because a smaller isotypic projection commutes
with every simultaneous permutation on the larger system, and the
larger projection is a linear combination of these permutations.

\subsection{A uniform estimate on the full tensor space}

For $K>0$ and nonnegative exponents $e_S$ put
\[
 K_S=K N^{e_S},\qquad P_S=\mathbf 1_{\{f_S\le K_S\}},\qquad
 G=\operatorname{proj}_{\bigcap_S\ker P_S}.
\]
For any subposet $D\subseteq 2^J$ define
\[
 X_D=\sum_{\substack{C\subseteq D\\ C\ \mathrm{a\ chain}}}
 (-1)^{|C|}\prod_{S\in C}P_S,\qquad X=X_{2^J}.
\]
Chains are strictly ordered by inclusion and the empty chain contributes
the identity. All these sums have norm bounded by a constant depending
only on $h$.

\begin{theorem}\label{a3:sieve}
Fix $d>0$ and choose $q>2(d+(h+2)p)$. Suppose that for every
incomparable pair $S,T$,
\begin{equation}\label{a3:spacing}
 e_{S\cup T}\ge e_S+e_T+q .
\end{equation}
Then $\|X-G\|_{\mathrm{op}}=O(N^{-d})$ uniformly in $K$ and the
admissible exponents. For all sufficiently large $N$ the nonzero
spectrum of $\sum_S P_S$ is bounded below by a positive constant
independent of $n,N,K$. Both $e_S=L3^{|S|}$ and
$e_S=L(2^{|S|}-1)$ work for $L\ge q$.
\end{theorem}

\begin{proof}
For the two examples, each of $|S|,|T|$ is at most $|S\cup T|-1$,
which gives \eqref{a3:spacing}. We first estimate a product across
incomparable cuts. Put $I=S\cap T$ and $U=S\cup T$. Let $R$ select a
single $S$ label of dimension $f$, let $Q$ select any collection of
$T$ labels of dimensions at most $b$, and let $M$ select $I$ labels
of dimensions at least $a>0$. For $c>0$ we claim
\begin{equation}\label{a3:cross}
 \|\mathbf 1_{\{f_U>c\}}MQR\|_{\mathrm{op}}^2
 \le N^{4p}fb/(ac).
\end{equation}
Compute the Hilbert--Schmidt norm on $AU$ only. Since $M$ commutes
with both projections, cyclicity and partial tracing give
\[
 \|MQR\|_2^2=\operatorname{tr}_{AU}((MQ)(MR))
 =\operatorname{tr}_{AI}\left[
 \operatorname{Tr}_{T\setminus I}(MQ)
 \operatorname{Tr}_{S\setminus I}(MR)\right].
\]
The partial traces use $AT$ and $AS$, respectively, as their original
systems. They are positive, supported on $M$, with traces at most
$N^{2p}b$ and $N^{2p}f$. They commute with permutations on $AI$ by
invariance under simultaneous permutations before tracing. Hence
each nonzero eigenvalue of the first occurs at least $a$ times, so
its norm is at most $N^{2p}b/a$. Likewise $MQR$ commutes with
permutations on $AU$. After the indicated restriction each nonzero
singular value occurs more than $c$ times. This proves
\eqref{a3:cross}, since extending by an identity preserves operator norm.

We use two kinds of domains $D$. One is the whole lattice. The other
is $\{J'\subseteq J:B\subsetneq J'\}$, restricted to one fixed
$B$ label of dimension $f_B\le K_B$. Every operator indexed by $D$
preserves this sector. For $T\in D$ let $Q$ select any $T$ labels
of dimensions at most $b\le K_T$, with the additional requirement
$b\le f_B N^{e_T}$ in the restricted case. Write
$A_D(v)=\sum_{J'\in D}\|P_{J'}v\|$. We prove, for vectors in the
specified domain and $r=h-|T|$,
\begin{equation}\label{a3:induction}
 \|QX_Dv\|\le C_r N^{2p-q/2+rp} A_D(v).
\end{equation}
The constants may depend on $h$. Group the chains according to their
first node $S$ outside the down-set of $T$. If there is none, or
$S$ strictly contains $T$, toggling $T$ cancels the terms after left
multiplication by $Q$, since $QP_T=Q$. This proves the base case
$r=0$. Each remaining group has $S$ incomparable with $T$ and equals
\[
 -Q X_{D_{\le I}} P_S X_{D_{>S}},
\]
where the subscripts restrict $D$ by inclusion. Indeed the preceding
nodes must lie in $I$ and the subsequent ones strictly above $S$.
The prefix commutes with $Q$ and $P_S$. When $I\in D$, toggling $I$
factors the prefix as $X_{D_{< I}}(1-P_I)$, so take
$M=1-P_I$ and $a=K_I$. Otherwise $I=B$, the prefix is empty,
and we insert the fixed bottom projection $M$ with $a=f_B$.

Split $P_S$ into its labels $R$ and put $c=N^qfb/a$ for each.
Writing $Z=X_{D_{>S}}$, we may write the relevant product as
$MQRZR v$ because $R$ commutes with $Z$. Split immediately before
$Z$ at $f_U=c$. The high projection commutes with $M,Q,R$ and
\eqref{a3:cross} bounds this contribution, up to the bounded prefix,
by $O_h(N^{2p-q/2})\|Rv\|$. The low contribution is bounded by a
constant times
\[
 \|\mathbf 1_{\{f_U\le c\}} Z Rv\|.
\]
Indeed the low projection commutes with $M,Q,R$ by nesting.
These contractions can be dropped in the norm bound without
moving the projection past $Z$. In both
bottom cases $b/a\le N^{e_T}$, so
\[
 c\le fN^{q+e_T}\le fN^{e_U},\qquad
 c\le K N^{e_S+q+e_T}\le K_U .
\]
Thus the induction applies with bottom $S$, fixed label $R$,
input $Rv$ and target $U$, whose remaining depth is at most $r-1$.
Here $A_{D_{>S}}(Rv)\le A_D(v)$ by nested commutation, and
$\|Rv\|\le\|P_Sv\|$. Summing over at most $N^p$ labels and at most
$2^h$ choices of $S$ proves \eqref{a3:induction}. Paying for the
label count at each level is harmless because the depth is bounded.

On the whole lattice write $A=A_{2^J}$. Taking $Q=P_T$ and summing
gives $A(Xv)\le\epsilon A(v)$ with $\epsilon=O(N^{-d})$. Each
nonempty chain product is bounded on $v$ by the norm of any one
of its factors on $v$, whence $\|(1-X)v\|\le C_h A(v)$.
For $\epsilon<1/2$ the iterates $X^jv$ are Cauchy by telescoping.
Their limit belongs to every kernel and equals $Gv$ since $GX=G$.
Starting the telescoping sum at $j=1$ gives
$\|(X-G)v\|\le 2C_h\epsilon A(v)$, and starting at zero gives
\[
 \|(1-G)v\|^2\le 4C_h^2\,2^h
 \left\langle v,\left(\sum_S P_S\right)v\right\rangle .
\]
These prove both claims.
\end{proof}

\begin{remark}\label{a3:additive}
The approximation is additive. It need not resolve a joint residual
that is exponentially small in $n$ when $N=n+1$.
\end{remark}

\section{Normal approximation along a nested chain}\label{chainproof}
We use the marginal observables and Gaussian variables of
Section~\ref{a4:section}. Even on a chain, the ordered spectral
expansion of the information observables can have complex coefficients.
To handle a singular covariance, we first show that the ordered
product is constant in each null direction.

\begin{lemma}\label{a4:null}
Index any strict chain of cuts in increasing order by $1,\ldots,m$.
Set $\Sigma_{ij}=\Re\langle a_i,a_j\rangle$. If $u\in\ker\Sigma$ is real,
then for all complex $z_j$ and $w$,
\[
 \prod_{j=1}^m e^{(z_j+w u_j)D_j}x
 =\prod_{j=1}^m e^{z_j D_j}x ,
\]
where the smallest cut is on the left. In particular the reverse
product with $z=0$ also fixes $x$.
\end{lemma}
\begin{proof}
Let $A_j=\sum_{i\le j}u_iD_i$, with $A_0=0$. We have $A_mx=0$
by the Gram identity. Thus $A_jx=-\sum_{i>j}u_iD_ix$.
By Schmidt decomposition each term on the right can be transferred
on $x$ to a Hermitian operator on the complement of cut $i$, hence
on the complement of cut $j$. Taking the partial trace of
$[A_j,|x\rangle\langle x|]$ therefore gives $[A_j,\rho_j]=0$.
Consequently $[A_{j-1},D_j]=0$, including on the kernel since the
extension is scalar. Move the accumulated factor $e^{wA_{j-1}}$
through the next exponential, leaving $e^{wA_j}$ on the right.
The last factor fixes $x$. With $z=0$ the product equals $e^{wA_m}$
as an operator, and reversing the order gives the same operator
by taking adjoints and conjugating $w$.
\end{proof}

\begin{lemma}\label{a4:smooth}
For the chain above put
$\phi(t)=\langle x,e^{it_1D_1}\cdots e^{it_mD_m}x\rangle$
(using the inner product linear in the second argument).
Let $\mu_n$ be the finite complex measure with Fourier transform
$\phi(t/\sqrt n)^n$, using the positive sign in the exponential.
Let $\nu$ be the law of the chain coordinates of $Z$.
For some fixed $B>0$, with $\epsilon_n^2=B\ln(n+1)/n$ and
$\eta_n=N(0,\epsilon_n^2 I_m)$,
\[
 \|(\mu_n-\nu)*\eta_n\|_{\mathrm{TV}}=O(n^{-1/2}).
\]
Here the norm is the mass of the variation measure.
\end{lemma}
\begin{proof}
Spectral expansion gives a finite sum of point masses before
smoothing. Lemma~\ref{a4:null} makes its transform constant along
$\ker\Sigma$, so the measure is supported on $(\ker\Sigma)^\perp$
by Fourier uniqueness (projecting onto this subspace preserves the
transform). The same holds for $\nu$. The independent Gaussian on
the orthogonal complement factors out. Work in orthonormal coordinates
on this support of dimension $q$, the case $q=0$ being immediate.

For $i<j$, transferring $D_j$ to the complement shows that
$\langle a_i,a_j\rangle$ is real, since the resulting two Hermitian
operators act on disjoint systems. Thus near zero the analytic branch
$F=\ln\phi$ with $F(0)=0$ satisfies
\[
 F(t)=-Q(t)+O(|t|^3),\qquad Q(t)=t^\top\Sigma t/2
\]
in the restricted coordinates. Choose $\delta,c>0$ so that
$\Re F(t)\le-c|t|^2$ on $|t|\le\delta$ and $Q(t)\ge c|t|^2$.
Fix an integer $k>q/2$. On $|t|\le\delta\sqrt n$, every derivative
through order $k$ of $R_n(t)=nF(t/\sqrt n)+Q(t)$ is bounded by
$C n^{-1/2}(1+|t|)^3$. This follows by Taylor expansion through
derivative order two and the factor $n^{1-j/2}$ at order $j\ge3$.
Using
\[
 e^{nF(t/\sqrt n)}-e^{-Q(t)}
 =R_n(t)\int_0^1 e^{-Q(t)+vR_n(t)}\,dv
\]
and differentiating, we bound the derivatives through order $k$ of
the difference times $e^{-\epsilon_n^2|t|^2/2}$ by
$n^{-1/2}$ times a fixed polynomial in $1+|t|$ times $e^{-c|t|^2}$.
Indeed the interpolated real part is at most $-c|t|^2$.

Outside this ball use $|\phi|\le1$ by unitarity and boundedness of
all fixed-order derivatives by finite spectral expansion. Derivatives
of order $j\le k$ of $\phi(t/\sqrt n)^n$ are $O(n^{j/2})$.
Gaussian derivatives absorb into a Gaussian with half the exponent
at bounded cost for large $n$. Thus each exterior $L^2$ norm after
smoothing is at most
\[
 C n^{k/2}\epsilon_n^{-q/2}
 \exp(-\epsilon_n^2\delta^2 n/8)=O(n^{-1/2})
\]
for $B$ sufficiently large. Plancherel now bounds the $L^2$ norm of
the density difference multiplied by $(1+|y|)^k$ by $O(n^{-1/2})$.
Cauchy--Schwarz with $(1+|y|)^{-k}$ proves the claim.
\end{proof}

\begin{theorem}\label{a4:chain}
Let $f_j$ be the Specht dimension of the Schur label on cut $j$
measured on $x^{\otimes n}$ along any fixed nested chain, and put
$F_j=\log f_j-nH_j$. Uniformly in real $u_j$,
\[
 \Pr(F_j\le u_j\ \forall j)
 =\Pr(\sqrt n Z_j\le u_j\ \forall j)
   +O\bigl(\log(n+1)/\sqrt n\bigr),
\]
provided $|u_j|\ge C_0\log(n+1)$ whenever $a_j=0$, for a sufficiently
large constant $C_0$. There is no compatibility assumption on the
logarithms of the marginals.
\end{theorem}
\begin{proof}
Put $\xi=x^{\otimes n}$ and $T_j=\sum_{\ell=1}^n D_j^{(\ell)}$.
The Schur projectors commute along a chain by nested permutation
symmetry. Also $T_i$ commutes with every Schur projector on cut
$j\ge i$, as it is invariant under simultaneous permutations there.
In the joint law of $T_j,F_j$ we have
\[
 \Pr(T_j-F_j\notin[0,v])\le(n+1)^p2^{-v}\quad(v\ge0).
\]
Indeed the marginal is block diagonal with each multiplicity
eigenvalue divided by the Specht dimension and repeated that many
times. Writing these eigenvalues before division as $p_i$, the
difference is $-\log p_i$ with probability $p_i$. There are at most
$(n+1)^p$ indices by the fixed-dimensional Weyl dimension formula
and the polynomial number of labels. Zero eigenvalues have no mass.

Write $l=\log(n+1)$. For $a_j\ne0$, the probability that $T_j$ lies
in any interval of length $O(l)$ is $O(l/\sqrt n)$. Indeed the
singleton case of Lemma~\ref{a4:smooth} compares $T_j$ plus independent
Gaussian noise of standard deviation $\sqrt{B\ln(n+1)}$ to a normal
with variance at least $n\|a_j\|^2$, within $O(n^{-1/2})$ in variation.
Enlarge the interval by a sufficiently large multiple of $l$ at
both ends to absorb the noise except with probability $O(n^{-6})$.
The preceding tail estimate gives the same concentration bound for
$F_j$. If $a_j=0$ then $T_j=0$ almost surely.

Let $P_j=1_{\{F_j\le u_j\}}$ and
$B_j=\Pr(G\le u_j-T_j)$ by functional calculus, with
$G\sim N(0,B\ln(n+1))$ using the chain constant of
Lemma~\ref{a4:smooth}. Put $J_j=1_{\{|F_j-u_j|\le C l\}}$.
Choose $C$ so large that
\[
 \|(I-J_j)(P_j-B_j)\xi\|=O(n^{-3}).
\]
In fact outside the window and when $T_j-F_j\le Cl/2$ the scalar
difference is bounded by $\Pr(|G|\ge Cl/2)$, and the exceptional
probability is $O(n^{-6})$. Moreover $\|J_j\xi\|^2=O(l/\sqrt n)$
by concentration, or by the tail bound when $a_j=0$ and $C_0$
is sufficiently larger than $C$.

Replace factors from smallest to largest in the expectation.
At step $j$ the difference is
\[
 \langle\xi,B_1\cdots B_{j-1}P_{j+1}\cdots P_m(P_j-B_j)\xi\rangle .
\]
Every factor preceding the difference commutes with $J_j$ and is a
contraction. Thus the window contribution is at most $\|J_j\xi\|^2$,
by inserting the projection on both sides, and the rest is $O(n^{-3})$.
This two-sided localization avoids a square-root loss. Spectral
expansion identifies the final ordered expectation with the lower
orthant of $\mu_n*\eta_n$ at $u/\sqrt n$, since the ordered
exponentials factor over copies. Lemma~\ref{a4:smooth} replaces
$\mu_n$ by $\nu$. Removing the noise costs $O(l/\sqrt n)$ by the
bounded densities of nonconstant coordinates and the Gaussian tail
outside a window of radius $C_0l$ in unscaled units for constant
coordinates. Summing over the fixed chain proves the assertion.
\end{proof}

\begin{remark}\label{a4:sharp}
One may also use sharp ordered projections first. Delete constant
coordinates after fixing their deterministic decisions (the Schur
tail bound costs $O(n^{-3})$ at the stated separation).
Replacing $B_j$ above by $1_{\{T_j\le u_j\}}$ gives the same uniform
orthant error without smoothing. Write $A(u)$ for that ordered
expectation and $P(u)$ for the Schur probability. For any random
shift $G$ with $\mathbb E\|G\|_1=O(l)$,
\[
 |A(u)-\mathbb E A(u-G)|
 \le 2\sup_v|A(v)-P(v)|+\mathbb E|P(u)-P(u-G)|
 =O(l/\sqrt n).
\]
Indeed cover each shifted coordinate interval by at most
$1+|G_j|/l$ intervals of length $l$ and apply the Schur concentration
bound. The identical estimate holds for the Gaussian orthant by
bounded marginal densities. Thus even Gaussian standard deviation
$l$ in unscaled units works on these coordinates: the exterior
Fourier estimate only improves, and the interior derivative bounds
remain uniform. This argument never uses monotonicity or positivity
of the ordered measure.
\end{remark}

\section{Uniform comparison at a unique minimum cut}\label{unique}
When only one cut minimizes entropy, the parties can recover its
bipartite success curve with little loss. The redistribution step
is closely related to the split-transfer protocol of Dutil and Hayden (2010,
\cite{dh},
Propositions~15--16 and Theorem~17) and to the
multiparty merging bounds of Colomer and Winter, Theorem~6.15.
We give a direct proof to specify the exact heralding guarantee.

\begin{theorem}\label{bounded}
Suppose exactly one separating cut $L:R$ minimizes entropy.
Write $P$ for its positive squared Schmidt spectrum and
$v$ for its surprisal variance. If $v>0$, uniformly over
\emph{all} positive integer ranks $M$, the optimal exact LOCC
and SEP probabilities differ from the bipartite optimum across
$L:R$ by at most $2^{-\Omega(n)}$. If $v=0$ the same holds
for $M\le(1-2^{-cn})2^{nH}$ for some $c>0$ and for $M>2^{nH}$.
In either case for fixed $0<\gamma<1$ the largest attainable log rank is
\[
 nH+\sqrt{nv}\,\Phi^{-1}(1-\gamma)+O(1),
\]
where $\Phi$ is the standard normal distribution function.
\end{theorem}
\begin{proof}
First measure the helpers on $L$ independently in random orthonormal
bases. For every nonempty subset $T$ of these helpers,
$H(RT)>H(R)$ by uniqueness. We show that the average trace norm
distance of the conditional normalized state on $R$ from
$\rho_R^{\otimes n}$ is exponentially small.

For one random basis, let $\mathcal M_i$ be the channel recording its
outcome and $\mathcal U_i$ the trace followed by uniform output.
Expand the product of $\mathcal M_i=\mathcal U_i+
(\mathcal M_i-\mathcal U_i)$. The term indexed by nonempty $T$ acts
on $\rho_{RT}^{\otimes n}$ by the product of centered channels on $T$,
up to uniform factors. For this term alone truncate the input to
eigenvalues at most $2^{-n(H(RT)-\delta)}$, then compress on $R$
to eigenvalues of $\rho_R^{\otimes n}$ at least
$2^{-n(H(R)+\delta)}$. Both discarded probabilities on the original
state are exponentially small by the bounded i.i.d.\ surprisal bound.
Trace contraction and the gentle projection inequality give exponentially
small total trace norm change, amplified by at most $2^{|T|}$ after
expanding the centered channels. The resulting positive matrix $Z$
has trace at most one, operator norm at most the first threshold and
reference support dimension at most $r=2^{n(H(R)+\delta)}$.

Write $d_i$ for the measured block dimensions, $d=\prod_{i\in T}d_i$.
For a fixed outcome tuple its centered block is the partial contraction
of $Z$ against $\bigotimes_i(|v_i\rangle\langle v_i|-I/d_i)$.
The covariance on Hermitian matrices of each factor is the orthogonal
projection onto traceless matrices divided by $d_i(d_i+1)$, by the
Haar second moment. Expanding $Z$ in orthonormal Hermitian bases
and using independence bounds the expected squared Hilbert--Schmidt
norm of this block by $\operatorname{tr}(Z^2)/d^2$.
Summing expected trace norms over $d$ outcomes costs at most
$\sqrt{r\operatorname{tr}(Z^2)}$, exponentially small for $2\delta$
below all the gaps. This proves closeness to uniform outcomes times
the reference state. Replacing uniform weights by actual probabilities
at most doubles the error by partial trace. Fix bases attaining this
average bound.

The same argument on the original input with sides reversed controls
the average change of the $L$ marginal when measuring the helpers
on $R$. Apply both sets of fixed bases. To see why the two bounds
combine, purify the reference marginal after each first outcome on
an enlarged $A$. By Uhlmann's theorem and the trace distance bounds,
the actual pure branch, after an outcome-dependent local isometry on
$A$, is within exponentially small average trace norm of the original
state with $L$ relabeled as local memory at $A$ (use Jensen's inequality
for the square root). Now apply the second measurement to both states.
Contractivity on the flagged outputs and the same normalization
argument transfer the second bound to the actual branches.
Indeed, for conditional states with weights $p_i,q_i$,
$\sum_i p_i\|\sigma_i-\tau_i\|_1\le
2\sum_i\|p_i\sigma_i-q_i\tau_i\|_1$
by the triangle inequality and the trace bound on $|p_i-q_i|$.
Zero-weight states may be chosen arbitrarily.
Thus the final pure branches have squared Schmidt spectra $q$ with
$\mathbb E\|q-P^{\otimes n}\|_1\le 2^{-\kappa n}$ for some $\kappa>0$,
by the trace norm eigenvalue inequality, sorting and padding by zeros.
No approximate output need be declared successful.

Let $T_j$ denote the sum after the first $j$ sorted probabilities.
By Vidal's formula the bipartite optimum for a spectrum $p$ is
$\min_{0\le j<M}T_j(p)/(1-j/M)$. This is also an upper bound
for SEP by the rank converse at each $j$. Discard branches where
$\|q-P^{\otimes n}\|_1>2^{-\kappa n/2}$, losing at most
$2^{-\kappa n/2}$ probability. Suppose $v>0$. For small fixed
$\delta>0$ and $\log M\le n(H+\delta)$,
$T_M(P^{\otimes n})\ge 2^{-\kappa n/4}$ for large $n$.
Indeed tilt $P$ towards larger surprisal to mean $H+2\delta$.
The relative entropy tends to zero with $\delta$, so a type
approximating this tilt has total mass at least
$2^{-\kappa n/8}$ eventually by the type bound. Each of its
words has probability at most $2^{-n(H+3\delta/2)}$.
More precisely the type has entropy equal to its cross entropy
minus divergence, exceeding $H+\delta$ since the divergence
is $O(\delta^2)$ by positive variance. Thus the first $M$
words can remove at most a vanishing fraction of the type.
At the minimizing $j$ for $q$, the ratio is at most one, hence
$1-j/M\ge T_M(q)\ge 2^{-\kappa n/4}/2$.
Replacing the numerator by its ideal value therefore costs
at most $2^{1-\kappa n/4}$. For larger ranks even the grouped
optimum is exponentially small by keeping the terms above
$2^{-n(H+\delta/2)}$ and applying Hoeffding and the rank converse.
If $v=0$ the same denominator argument works directly for
$c<\kappa/4$, and rank forbids all targets above $2^{nH}$.

For $v>0$ and $J=-\log P^{\otimes n}$ sampled under that law,
\[
 F_{2^{-u}}(\operatorname{diag}P^{\otimes n})
 =\Pr(J<u)+O(n^{-1/2})
 =\Phi((u-nH)/\sqrt{nv})+O(n^{-1/2})
\]
uniformly. The subtracted expectation of $2^{J-u}$ on $J<u$
is bounded by summing unit intervals with geometric weights,
each interval having mass $O(n^{-1/2})$ by Berry--Esseen.
At $u=\log M$ this bounds failure from below. At
$u=\log M-\log(\gamma/2)$, capping as in Theorem~\ref{fail}
gives the complementary bound on the ideal spectrum whenever
the retained mass exceeds $\gamma/2$. Take a sufficiently large
constant displacement on either side of the predicted quantile.
The strictly positive normal density gives strict margins
dominating both errors, also after rounding. If $v=0$ use
the guaranteed rank $\lfloor(1-2^{-cn})2^{nH}\rfloor$,
with rank one free. Thus the log-rank error in the flat case is
even exponentially small for $H>0$.
\end{proof}

\section{Uniform losses and finite randomness}\label{protocol}

The independent helper measurements in Theorem~\ref{a1:block}
were chosen for their moments. A finite ensemble reproduces the
estimates needed for the exponent. We give the randomness cost
separately from the cost of the final operation at the terminals.

\begin{theorem}\label{a1:phase}
For all sufficiently large $n$, simultaneously as a bound for every
$x,s$, a helper ensemble independent of $x,s$ followed by the grouped
filter of Theorem~\ref{a1:block} achieves
\[
 M=\max\{1,\lfloor2^{ns}/[b(n)(3n)^m]\rfloor\},\qquad
 p\ge\frac{2^{-nE_x(s)}}{2m!\binom{n+m-1}{m-1}}.
\]
Each helper uses polynomially many gates and at most $O(n)$ fair bits in the worst case, with no further loss in the displayed probability.
\end{theorem}
\begin{proof}
Pad each helper block to the smallest dimension $d=2^l$ with $l\ge2$ that fits. Measure in the Walsh basis multiplied on the left by a diagonal of four-wise independent uniform fourth roots of unity. Announce the seed and outcome. For analysis choose a column uniformly and multiply it by $\sqrt d$. Conditional on the column index, its entries $z_i$ are still four-wise independent uniform fourth roots. Restrict to the original coordinates.
Fix all other helpers. For any matrix coefficients $C_{ij}$, put $D(z)=\sum_{ij}\bar z_i z_j C_{ij}$. With $g$ standard circular complex Gaussian, expansion gives
\[
\mathbb E\|D(z)\|_2^2
=\Big\|\sum_i C_{ii}\Big\|_2^2+\sum_{i\ne j}\|C_{ij}\|_2^2
=\mathbb E\|D(g)\|_2^2-\sum_i\|C_{ii}\|_2^2 .
\]
Indeed the two pairings coincide on the all-equal indices for phases, whereas the Gaussian fourth moment counts both. Linear or conjugate-linear expressions have unchanged mean squared norm by isotropy. Apply this comparison one helper at a time to $F_S^*F_T$, $F_S^*Y$ and $Y^*Y$ in the finite-block proof. Each expression is constant, linear, conjugate-linear or of the displayed form in that helper. Thus all three expected squared norms are bounded above by their Gaussian counterparts. Moreover $\mathbb E F_S^*F_S=I$ and $\mathbb E\|Y\|_2^2=1$ still hold. In particular $\mathbb E\|F_S^*F_S-I\|_2^2=\mathbb E\|F_S^*F_S\|_2^2-k_S$, so the diagonal cancellation survives. The rest of the tail bound is unchanged. Separate quadratic homogeneity converts the uniform column average into the sum of the unnormalized physical masses.

Identify the coordinates with $\mathbb F_{2^l}$ in a binary basis. Evaluate
a random cubic with four independent uniform coefficients and use two
output bits for the phase. Vandermonde invertibility gives independence
at four distinct coordinates. A fixed irreducible modulus per length
suffices. Reversible polynomial arithmetic, a phase gate, uncomputation
and Hadamards implement the inverse basis change in polynomial size.
The seed costs $4l$ bits.

Finally Lemma~\ref{a1:transfer} gives
$d_n((s-\Delta_n)_+)\ge 2^{-nE_x(s)}/[m!\binom{n+m-1}{m-1}]$
with $n\Delta_n\le m\log(en)$ by the binary entropy bound.
Apply Theorem~\ref{a1:block} at this lower threshold with relative
loss at most $1/2$. Rank one is always free.
\end{proof}

\subsection{Terminal implementation on one block}

\begin{proposition}\label{a1:cost}
Let $a'=d_A^n$, $b'=d_B^n$, $r'=\min(a',b')$. Given the classical
transcript and the Schmidt data of its conditional state, the terminal
step uses $O(a'b'\,(n+1))$ one- and two-qubit gates with arbitrary exact
one-qubit rotations, $O(n+1)$ auxiliary qubits and $O(n+1)$ communicated
bits. With fixed algebraic input amplitudes and the phase ensemble,
the transcript-dependent gate list admits deterministic classical
compilation in $2^{O(n)}$ bit operations, with gates specified by exact
algebraic data. The target integer is supplied.
\end{proposition}
\begin{proof}
Use binary registers and an extra flag separating the physical subspace
from a label space. For each nonzero Schmidt pair swap its local vector
with its own unused label on each side. To implement a swap, reduce the
vector to a coordinate by two-level rotations confined to the physical
space, exchange that coordinate with the label, and undo the reduction.
This fixes every orthogonal physical vector and all other labels. Each
reduction uses at most the local dimension many rotations by eliminating
one entry at a time, including a phase correction. Any two basis strings
can be mapped by bit flips and controlled additions modulo two to zero
and a unit string. A controlled rotation on the differing bit tests all
remaining bits by a reversible AND chain. This costs $O(n+1)$ gates and
scratch bits (a Toffoli uses a constant number of controlled square roots
of $X$ and controlled additions). Thus the two lists cost
$O((a'+b')r'(n+1))$. Grouping and relabeling can use permutations
decomposed into linearly many transpositions on a padded register of
size $O(r')$, separating quotient and remainder of the zero-based index
by $M$. Measure the quotient and transmit it. The filter uses one
controlled flag rotation per relevant index. This also bounds the cost
when the last group is incomplete. Zero states can be rejected.

Here are details of uniformity for algebraic data. Enumerating the tensor
entries and contracting the announced columns takes $2^{O(n)}$ operations
in a fixed conjugation-closed number field containing the amplitudes,
$i$ and $\sqrt2$. Products have length $O(n)$ and admit common denominators
of $O(n+1)$ bits up to fixed constants, so even the sums have polynomial
bit length in $n$. It remains to check polynomial bit cost in the
\emph{explicit} matrix size and entry length. Write $X$ for this matrix.
Form the characteristic polynomial of $XX^*$ and take its field norm to
obtain a rational polynomial containing all eigenvalues. Use its
square-free part and isolate real roots. For each positive candidate
$\lambda$, solve $(XX^*-\lambda I)u=0$, skipping empty kernels.
Within a kernel orthogonalize without normalizing: subtract from each
selected column its projection onto the preceding original columns
using their Gram inverse. Normalize each resulting vector separately.
For a normalized vector $u$ the partner is
$\overline{X^*u}/\sqrt{\lambda}$. This convention gives positive Schmidt
coefficients. Repeated roots require no choice across different eigenspaces.

For precision, the polynomial bit estimates can be seen as follows.
Characteristic coefficients, kernel minors and Gram projections use
determinants or ratios of minors of polynomial order, computable by
elimination or interpolation. Clearing denominators, the permutation
expansion bounds degrees and coefficient bit lengths polynomially,
including when $\lambda$ is a formal variable. Kernel bases can use
one common pivot minor as denominator. Gram projections are then a
second determinant stage of polynomial size. Square-free reduction
uses a polynomial gcd (equivalently solve for a least-degree monic
common multiple by linear equations and divide the product by it).
For an integer square-free polynomial, its nonzero discriminant and
the root bound $1+\max_{i<d}|a_i/a_d|$ give inverse-exponential
separation in a polynomial of degree and coefficient length.
Real roots can be counted below a rational nonroot $c$ by the signature
of the trace form $(u,v)\mapsto\operatorname{Tr}((c-z)uv)$ in the
rational quotient by that polynomial: each real root contributes the
sign of $c-z$, each conjugate pair contributes zero. Together with the
signature for multiplier one this gives the count. Rational symmetric
elimination uses one- or two-dimensional pivots with Schur entries
ratios of minors. Bisect only occupied intervals, handling rational
roots separately. This gives polynomial bit isolation and refinement.

In particular zero and sign tests of real expressions in a fixed number
of isolated roots are polynomial: clear known nonzero denominators and
form the characteristic polynomial of multiplication by the numerator
in the tensor product of the defining rational quotients, including the
fixed field. Its roots include the desired value by evaluation.
Removing zero factors gives a reciprocal root bound away from zero,
so polynomially many bits of interval refinement decide the test.
Complex tests use real and imaginary parts. For gate descriptions,
eliminating amplitudes can use the original entries and square roots
of partial sums of squared moduli, since the accumulated entry is chosen
real nonnegative at each step. Thus each rotation uses only one
eigenvalue and boundedly many radicals over rational functions of it,
and each filter uses at most two eigenvalues. Partial sums use a common
normalization and polynomial-size denominators. Positive radicals can
be specified by their radicands and the positive branch. No joint
splitting field of all eigenvalues is needed. This proves the stated
compilation bound in the exact rotation model.
\end{proof}

\begin{remark}
These costs refer to a realized branch, with the classical transcript
available at both terminals. They do not assert polynomial cost for
a full block in $n$, exact synthesis over a fixed finite gate set, or
stability of exact success under rounding.
\end{remark}

\section{Polynomial-size exact protocols on the asymptotic frontier}
\label{circuits}
A dense terminal decomposition on all $n$ copies can be prohibitively
large. The distinction between a logarithmic \emph{total} loss and a
vanishing loss \emph{per copy} changes the circuit problem.

\begin{theorem}\label{compiled}
Fix dimensions and a known pure state. Allow arbitrary exact one-qubit
rotations and controlled gates with classical feedforward. Every point
$(s,E_x(s))$ with finite cost admits polynomial-size exact LOCC circuits
on $n$ copies with actual success probability $q_n$ satisfying
\[
 \log M_n\ge ns-O(n\log\log n/\log n),\qquad
 -\log q_n\le nE_x(s)+O(n\log\log n/\log n).
\]
For fixed algebraic amplitudes the local gates can be specified by
polynomial-length algebraic descriptions and generated in polynomial
bit time given the integer block target. No exact synthesis over a
fixed finite gate alphabet is asserted.
\end{theorem}
\begin{proof}
Take $k=\max(1,\lfloor\log n\rfloor)$ and discard fewer than $k$
copies. Use the finite-seed protocol of Appendix~\ref{protocol} on
each block independently. Take the target to be the largest power of two not
exceeding the rank guaranteed by Theorem~\ref{a1:phase}. The proof
there works at any smaller target as well. Require all blocks to
succeed and concatenate the outputs. Both losses are
$O(\log(k+1))$ per block, including the endpoint and the free
rank-one case. The unused copies cost $O(k)$ in log rank.
Use the phase ensemble. All seed and outcome tuples
on one block number $2^{O(k)}$, so even a complete table of
the conditional circuits in Proposition~\ref{a1:cost} has
polynomial size and, for fixed algebraic amplitudes, polynomial
generation time. For the binary field one can enumerate monic
polynomials of degree $O(k)$ and test irreducibility by trial
division in $2^{O(k)}$ time. Reuse the table on each block.
No table indexed by full $n$-copy histories is needed.
\end{proof}

For a numerical implementation, replacing $G$ gates to operator-norm
error $\epsilon/G$ changes output trace distance by at most
$\epsilon$ by telescoping, including classical records. At exponential
cost one needs correspondingly small absolute error to control the
conditional output. This approximation statement does not give
exact heralded conversion. The blocking argument also does not give
the fixed-error dispersion or logarithmic total loss with polynomial
terminal circuits.

\begin{corollary}
The deterministic rate $m_*$ also admits polynomial-size
nonuniform exact circuits with the same order of rate loss.
\end{corollary}
\begin{proof}
Hardwire the measurement trees of Proposition~\ref{det} on the
same logarithmic blocks. Their depth is fixed and the branching
factor is polynomial in $n$. At the terminals let $\lambda_i\le1/M$
be the positive Schmidt probabilities. Partition $[0,M)$ into
consecutive half-open intervals of lengths $M\lambda_i$.
For $t\in[0,1)$ the points $t+j$, $0\le j<M$, hit distinct
intervals. Their index set $J$ is constant between fractional
parts of the endpoints. With $w_J$ the measure of the corresponding
set of $t$, we have $\sum_{J\ni i}w_J=M\lambda_i$ by integration.
The diagonal Kraus entries
$\mathbf1_{i\in J}\sqrt{w_J/(M\lambda_i)}$ give a complete
instrument on the support yielding uniform rank $M$ after relabeling.
Only linearly many outcomes occur. All local instruments thus admit
unitary dilations of polynomial dimension, implementable by two-level
rotations. Finding the good signs efficiently is not assumed.
\end{proof}

\section{Application to exact catalysis on success}\label{catalysis}
In this section only, the same parties may share a finite-dimensional
catalyst, possibly mixed, which must be returned exactly in product
with the target on success. There is no return constraint on failure.
The dimension can vary without a prescribed bound. We consider LOCC.
For bipartite pure states, Duan, Feng and Ying \cite[Theorem~1]{dfy}
showed that the optimal success probability with pure catalysts is
the supremum over $k$ of the $k$th root of the optimal probability
for converting $k$ copies to $k$ copies. See also \cite{fdy,turgut}.
We extend the construction to separated helpers, using compatibility
of LOCC with direct sums \cite[Proposition~2.14]{jv}, and obtain
a matching upper bound for mixed catalysts at interior rates.

\begin{theorem}\label{catalytic}
Let $S=\sup\{s:E_x(s)<\infty\}$. Write $p_n^{\rm cat}(M)$ for
the supremal success in this model. For $s=(\log M)/n<S$,
\[
 p_n^{\rm cat}(M)=2^{-nE_x(s)} .
\]
Above $S$ the probability is zero. At equality we have $p_n^{\rm cat}(M)\le 2^{-nE_x(S)}$. Pure catalysts suffice for the supremum in the displayed
formula. In particular the closed success exponent is unchanged.
The rate at any required positive failure exponent is $H$, whereas
the deterministic rate is still $m_*$. For fixed $0<\gamma<1$ the
largest log rank actually attainable with success at least $\gamma$ satisfies
\[
 \log M_n^{\rm cat}(\gamma)
 = nH+\sqrt{2nV\ln(1/\gamma)}+o(\sqrt n),
\]
with $O(1)$ remainder when $V=0$.
\end{theorem}
\begin{proof}
Fix a path and positive price $t$. The squared cost $N^2$ in
Theorem~\ref{a7:dual} is multiplicative and nonincreasing on average
under local instruments. On mixed states take its convex roof, the
infimum of ensemble averages. Applying the pure inequality to each
component proves monotonicity on average. The roof on a product of a
pure state and any mixed state factors, since every decomposition
has the same pure factor by support. It is positive on unit states:
each contracted tensor has Hilbert norm at most the product of the
root norm and the other operator norms, hence at most the cost.
The catalyst therefore cancels, giving
$p M^{1/t}\le N(x)^{2n}$. Minimize over paths and weights and use
$E_x(s)=\sup_{t>0}(s-F_x(t))/t$ by closed convex duality
(the nondecreasing convex cost has nonnegative supporting slopes,
with boundary slopes obtained by limits). Above the smaller terminal
log dimension take $t\downarrow0$.

For the reverse direction suppose $k$ copies of a pure input $a$
can produce $k$ copies of a pure target $b$ with probability $P>0$
by a finite LOCC tree. Put $q=P^{1/k}$. Use a pure catalyst with
coherent, locally orthogonal flags $i=0,\ldots,k-1$, carrying
$a^{\otimes i}b^{\otimes(k-1-i)}$ and squared weights
$w_i\propto q^{-i}$. Pad registers if necessary. On flags $i<k-1$
a local rearrangement supplies $b$ and increments the register
content. On the last flag run the $k$-copy tree. To preserve coherence
use the same classical transcript in every sector: at each node
on the other flags use scalar Kraus operators with squared moduli
given by the tree's conditional next-outcome probabilities given
eventual success and the history. Histories of zero conditional
probability can use any completion. These controlled operations are
complete on the flag blocks. Refine all successful leaves to pure
outputs and correct phases on the last flag. For a successful leaf
of original mass $P_j$, the other sectors receive amplitude
$\sqrt{P_j/P}$ and the last receives $\sqrt{P_j}$. Since
$w_i=q w_{i+1}$ and $P w_{k-1}=q w_0$, cycling the flags restores
the catalyst with common amplitude $\sqrt{qP_j/P}$.
Summing gives success $q$. This is the weighted direct-sum
construction, not an assumption that a branch flag can be read.

Apply this to $a=x^{\otimes n}$ and $b=\Phi_M$. For $0<s<S$
the literal-rank exponent at lengths $kn$ is $E_x(s)$ by
Corollary~\ref{a1:interior}, attained asymptotically by finite trees.
Taking $k$ large proves the equality of suprema. Rank one is free.
The closed exponent follows also at the endpoint by the original
achievability. For $s<H$ the supremum one allows actual successes
arbitrarily close to one, including exponentially small failure
at any prescribed exponent. The finite catalyst may depend on
the block length and the desired accuracy. Above $H$ the success decays exponentially.
For deterministic conversion on each cut the largest squared Schmidt
coefficient cannot decrease on average for pure ensembles: after a
local measurement the opposite marginal averages to the initial one
and the largest eigenvalue is convex. Take the supremum of this
ensemble average over decompositions of the mixed catalyst. As for
the roof above, pure factors pull out, and the positive catalyst
factor cancels for deterministic return. Thus the cut min-entropy
bound still applies.

Finally if $V>0$ then $S>H$ and Theorem~\ref{a4:moderate} gives
$nE_x(H+b/\sqrt n)\to b^2/(2\ln(2)V)$ for $b>0$.
Use strict margins on each side of the resulting quantile.
If $V=0$, $S=H$ and the upper bound excludes every larger rank.
For $H>0$ use a power of two strictly below $2^{nH}$ within one
bit of it, and otherwise use rank one. Neither the supremum
nor the catalytic dimension is assumed to stabilize.
\end{proof}

For example, a nonflat binary link has $V>0$. At success above
one half its unassisted Gaussian correction is negative. Allowing
exact return on success gives a positive correction. This model permits the catalyst
to be consumed on failure. We do not determine the correction
when return is required on every branch.

\begin{proposition}[A strict endpoint]
If on some separating cut the input has Schmidt rank exactly $M$
and least positive squared Schmidt coefficient $\mu$, then
$p^{\rm cat}(M)\le M\mu$ even with mixed catalysts.
\end{proposition}
\begin{proof}
Fix a catalyst $\omega$ and let $r$ be the least possible maximal
Schmidt rank among its pure decompositions on this cut. Among
decompositions of ranks at most $r$, minimize the average $r$th
largest squared Schmidt coefficient, obtaining $C$. The convex hull
of the graph of this continuous coefficient on the compact
rank-constrained set is compact, so the minimum exists. It is positive
by minimality of $r$. Start with a minimizing ensemble. Pure refined
branches have rank at most $Mr$. The spectral tail starting at $Mr$
is nonincreasing on average by convexity of the complementary Ky Fan
sum on the unmeasured side. Its initial average is $\mu C$.
Successful branches factor into the target and pure components of
$\omega$ of ranks at most $r$, with conditional weights furnishing
a decomposition of $\omega$. Their contribution is at least $pC/M$.
Cancellation proves the bound.
\end{proof}
For the spectrum $(3/4,1/4)$ and $M=2^n$, independent filtering
therefore remains optimal with success $2^{-n}$, strictly below
$2^{-nE_x(1)}=(\sqrt3/2)^n$.

\section{A single instrument for all network demands}

Suppose the terminals announce the requested rank only after the
network has distributed entanglement. How much does the delay cost?
The bipartite ensemble of Jonathan and Plenio (1999, \cite{jp},
Theorem~2) lets us retain a range of possible ranks on each edge.
Unlike universal concentration for an unknown input (Matsumoto and
Hayashi, 2005, \cite{mh}, Theorems~10--12), our instrument may depend
on the state. Only the demand is unknown. The parties finish routing before
learning it. The terminals then compare the requested rank with
the recorded rank and reduce the latter deterministically if it suffices.

\begin{theorem}[One instrument for all demands]\label{a8:flow}
Fix a finite undirected graph with distinct terminals. Each edge $e$
carries $n$ copies of a finite-dimensional unit pure state $x_e$ on
the endpoints and any fixed number of separate helpers private to
that edge. The input is the product over edges. A vertex can jointly
operate on all its registers. Write $p_n^{\rm SEP}(M)$ for optimal exact
heralded success at rank $M$ under separable operations.
There is a single LOCC instrument producing a flagged maximally
entangled state of log rank $L_n$ (zero allowed), by independent
edge preparation and routing, and a constant $c$ such that uniformly
for real $u\ge0$, for all sufficiently large $n$,
\[
 (1-O(n^{-1}))p_n^{\rm SEP}(\lceil 2^{u+c\log(n+1)}\rceil)
 \le \Pr(L_n\ge u)\le p_n^{\rm SEP}(\lceil 2^u\rceil).
\]
In particular the optimal expected exact log rank under separable
operations exceeds $\mathbb E L_n$ by at most $O(\log(n+1))$.
This includes a single edge with arbitrary separated assistance.
\end{theorem}

\begin{proof}
We use the finite-block joint residual bound in its pre-conversion
form. For an edge, independently measure each helper in a random Haar
basis and let $\lambda_1\ge\cdots\ge\lambda_d$ be the normalized
squared Schmidt coefficients conditional on the outcomes, sampled
with their Born probabilities. The bound used is
\[
 \mathbb E\sum_{j>m}\lambda_j\ge(1-O(n^{-1}))d_{e,n}(s),
 \qquad m=\lfloor 2^{ns}/b_e(n)\rfloor\ge1,
\]
where $b_e\ge1$ is polynomial and $d_{e,n}$ is the edge residual.
Indeed the unnormalized squared tail in the Gaussian contraction
bound is separately homogeneous of degree two in each helper vector.
Averaging its radial factors gives exactly the number of basis tuples,
and normalizing each branch inserts its Born weight. This step needs
the tail estimate before optimization over target ranks. The same pre-filter estimate
holds for the finite phase ensemble of Theorem~\ref{a1:phase}
with the same $1-O(1/n)$ factor. We use this finite version.

Set $\lambda_{d+1}=0$. On the Schmidt support Alice (the first endpoint)
uses diagonal Kraus operators with entries
$\mathbf 1_{i\le k}\sqrt{(\lambda_k-\lambda_{k+1})/\lambda_i}$
at coordinate $i$ for outcome $k$. Their squared entries sum to one
by telescoping. The output has rank $k$ and is maximally entangled
with probability $k(\lambda_k-\lambda_{k+1})$. Its rank $K_e$ satisfies
\[
 \Pr(K_e\ge m\mid\lambda)=m\lambda_m+\sum_{j>m}\lambda_j
 \quad(1\le m\le d),
\]
with zero tail beyond $d$. Convert deterministically to
$B_e=\lfloor\log K_e\rfloor$ Bell pairs by majorization.
The instrument has no demand parameter.

Put $D_e=\log\min(d_{e,1},d_{e,2})$ for the endpoint dimensions.
List the distinct cut label entropies in $[0,D_e]$ together with
$0,D_e$ in increasing order. For successive entries $s,s'$ take
the difference of the two good projections applied to $x_e^{\otimes n}$,
using zero as the projection after the last entry. These vectors are
orthogonal since the good spaces decrease. Their squared norms define
a random variable $W_e$ taking value $ns$ on that layer, so
$\Pr(W_e\ge ns)=d_{e,n}(s)$ at list entries. There are polynomially
many entries. Each layer is a sum of at most $a_e(n)2^{ns}$ products
across separating cuts, with $a_e$ polynomial. Indeed it belongs to
the next bad sum, whose labels have entropy at most $s$ by strict
thresholding. Each Schur space has polynomial multiplicity times
Specht dimension at most $2^{ns}$, and the last layer uses the
smaller endpoint bound.

Take the $W_e$ independent. With $\ell_e=\log b_e(n)+2$ the preceding
tail estimate gives, at every list value $w$,
\[
 \Pr(B_e\ge w-\ell_e)\ge(1-C_e/n)\Pr(W_e\ge w).
\]
For $w\le\ell_e$ this is automatic, otherwise use
$\lfloor\log\lfloor2^w/b_e(n)\rfloor\rfloor\ge w-\ell_e$.
Thus $B_e$ stochastically dominates $I_e(W_e-\ell_e)_+$,
where $I_e$ is an independent zero-one variable of mean $1-C_e/n$.
Checking positive support points suffices. Couple by inverse distribution
functions independently on each edge. Write $C(v)$ for minimum
terminal cut capacity at weights $v$. Integral flow and swapping yield
$L_n=C(B)$, discarding unused pairs. By monotonicity and conditioning
on all indicators being one,
\[
 \Pr(L_n\ge u)\ge(1-O(n^{-1}))\Pr(C(W)\ge u+\textstyle\sum_e\ell_e).
\]

For the converse, sum all tensor layers with $C(W)<v$ into a vector
$z$. Each tuple uses its own minimizing vertex cut. Uncut edges stay
entirely on one side. Expand cut edges into their separating products,
orienting the private helpers separately in each term. Privacy makes
the assignments consistent. Hence $z$ has total separating rank
at most $P(n)2^v$ for a polynomial $P\ge1$ including the tuple count,
and $\|x^{\otimes n}-z\|^2=\Pr(C(W)\ge v)$ for $x=\bigotimes_e x_e$.
Refine successful separable branches into product Kraus maps to the
terminals, resolving garbage locally. Each sends the input to a scalar
multiple of the rank-$M$ target by purity, and $z$ to rank at most
$P(n)2^v$. Best rank approximation and trace nonincrease therefore give
\[
 (1-P(n)2^v/M)p_n^{\rm SEP}(M)\le\Pr(C(W)\ge v).
\]
Use $v=u+\sum_e\ell_e$ and $M\ge(n+1)P(n)2^v$. This proves the
first inequality. Reducing any larger output to the requested rank
proves the other. Every exact flagged yield has log rank bounded by
a constant times $n$ by the terminal cut. Integrating the tail
inequalities thus costs the horizontal shift plus $O(1)$, also for
a supremum over instruments.
\end{proof}

\begin{corollary}[Mean and fluctuations]\label{a8:mean}
For each edge let $H_e$ be its minimum cut entropy. For every minimizing
helper subset $S$ let $\rho_{e,S}$ be the marginal on its first endpoint
and $S$. With independent standard real Gaussian vectors $g_e$ on the
realifications of the edge spaces put
\[
 Y_e=\min_S\Re\langle g_e,(-\log\rho_{e,S}-H_e)x_e\rangle,\qquad
 Z=\min_{F:\,\sum_{e\in F}H_e=C(H)}\sum_{e\in F}Y_e ,
\]
where $F$ ranges over terminal cuts and logarithms act on the support.
The routed yield satisfies
\[
 (L_n-nC(H))/\sqrt n\ \Longrightarrow\ Z,\qquad
 \mathbb E L_n=nC(H)+\sqrt n\,\mathbb E Z+O(\log(n+1)).
\]
The same mean expansion holds for the optimal separable yield.
In fact the routed yield admits a coupling with
$\mathbb E|L_n-nC(H)-\sqrt n Z|=O(\log(n+1))$.
\end{corollary}
\begin{proof}
By the comparison for $d_{e,n}$ in the proof of Theorem~\ref{a4:rank},
$(W_e-nH_e)/\sqrt n$ converges in distribution to $Y_e$:
between entries the survival function uses the next entry, and
above $nD_e$ it is zero by the smaller terminal cut (on symmetric
inputs complementary Schur labels agree). Nonzero continuity
thresholds suffice. We detail the moment control since weak convergence
alone would not justify the mean.

Suppress the edge index. On a single cut the simultaneous law of log
Specht dimension $\log f$ and $n$-copy surprisal $J$ has
$J-\log f=-\log p_i$ with probabilities $p_i$ indexed by polynomially
many Schur labels and multiplicity eigenvectors, since each eigenvalue
is $p_i/f$ repeated $f$ times. Thus this difference exceeds
$K\log(n+1)$ with probability $O(n^{-4})$ for large fixed $K$.
Also $\log f$ differs from $n$ times label entropy by $O(\log(n+1))$.
The high tail of $W$ at $t$ is bounded by the single high-label
probability on any minimizing cut. For the low tail $\Pr(W<t)$,
enlarge every low space to $f\le 2^t(n+1)^{a3^{|S|}}$ with fixed
sufficiently large $a$. The operator-norm chain inclusion-exclusion
bound with error $O(n^{-4})$ bounds the deficit by that error plus
a constant times the sum of the individual enlarged low probabilities:
each nonempty chain intersection is contained in any constituent.
Consequently the upper and lower tails at $nH\pm z\sqrt n$, $z\ge1$,
are bounded by $C\exp(-cz^2)+O(n^{-4})$ for positive constants,
by Hoeffding's inequality for the bounded independent surprisals
on each cut, whose means are at least $nH$ (equal on the chosen
upper cut). The logarithmic shifts are at most $z\sqrt n/2$ for
large $n$. Since the standardized range is $O(\sqrt n)$ this gives
bounded second moments.

Independence gives joint convergence. In the minimum of cut sums
every nonminimizing cut has a diverging positive standardized gap,
so the centered and scaled $C(W)$ converges to $Z$. Its absolute
value after centering and scaling is bounded by the sum of absolute
standardized edge deviations, giving uniform integrability.
The two bounds in the proof of Theorem~\ref{a8:flow} sandwich the
routed survival function between those of $C(W)$ shifted by
$O(\log(n+1))$ in either direction with factors $1+O(n^{-1})$.
For the upper bound use $v=u-\log((n+1)P(n))$.
This transfers weak convergence at continuity points and, by integration
over an interval of length $O(n)$, changes the mean by $O(\log(n+1))$.

We prove the stronger coupling estimate. For a single edge put
$l=\log(n+1)$. We claim that the integral over $u\in\mathbb R$
of the absolute difference of the survival functions of $W$ and
$nH+\sqrt n Y$ is $O(l)$. Outside $|u-nH|\le A\sqrt{nl}$ the
preceding tails give $O(1)$ for fixed large $A$. Inside, bracket
$d_n(u/n)$ by the two staggered tests in \eqref{a4:sieve}, taking
the sieve error $O(n^{-4})$. A nonminimizing cut still incurs a
linear deviation. For each remaining chain the thresholds in
Theorem~\ref{a4:chain} have the form $u-nH+\Delta_j$ with
$|\Delta_j|=O(l)$ independent of $u$. In that proof retain the
window error as
$\Pr(|F_j-u+nH-\Delta_j|\le Cl)+O(n^{-3})$.
This estimate before applying concentration holds even across a
constant coordinate. Its integral over the window is $O(l)$ by
Tonelli. The smoothed variation error in Lemma~\ref{a4:smooth}
integrates to $O(\sqrt l)$. Finally the noisy and unshifted Gaussian
orthants as functions of $u$ each jump once, at thresholds differing
by at most $\max_j|G_j-\Delta_j|$ for the unscaled Gaussian noises
$G_j$. The expectation is $O(l)$. Sum over chains and apply the
same poset identity as in Theorem~\ref{a4:rank}. This proves the claim.

Quantile coupling realizes that integral as expected absolute
difference, by nesting the two events at every threshold. Couple
edges independently. The minimum of cut sums is $1$-Lipschitz in
the sum norm, even on real weights. Replacing $C(nH+\sqrt n Y)$
by $nC(H)+\sqrt n Z$ costs exponentially little in expectation:
if there is a positive cut gap $\delta$, use the smallest one and
observe that nonminimal cuts cannot win on
$2\sum_e|Y_e|<\delta\sqrt n$. Elsewhere the difference is bounded
by $2\sqrt n\sum_e|Y_e|$ and the Gaussian tail applies.
Finally the two shifted bounds for $L_n$ cost $O(l)$ in integrated
absolute survival difference from $C(W)$, since a shift costs at
most its length and the multiplicative errors cost $O(1)$ on the
$O(n)$ range. The triangle inequality and quantile coupling finish
the proof.
\end{proof}

\begin{remark}\label{a8:example}
Two identical pure pairs in series with entropy $H$ and positive
surprisal variance $V$ give optimal mean
$nH-\sqrt{nV/\pi}+O(\log(n+1))$, since the minimum of two independent
centered normals is half their sum minus half their absolute difference,
and the difference has variance $2V$. This loss persists with joint
processing at the repeater. Shared helpers would invalidate the
termwise placement in the converse.
\end{remark}

\subsection{Exponent composition and the role of private helpers}\label{composition}
The same layers give a useful exact composition rule. If $E_e$
denotes the cost function of edge $e$, then the network cost is
\[
 E_G(s)=\min_{C(v)\ge s,\ 0\le v_e\le D_e}\sum_e E_e(v_e).
\]
An empty feasible set has value $+\infty$. For the upper bound run the edge protocols at $v_e$, require
all of them to succeed, round down to whole ebits and route by
integral flow. For the lower bound take the low layers of the
converse proof of Theorem~\ref{a8:flow} at threshold $n(s-\delta)$, $\delta>0$. Their
total separating rank is negligible relative to the target.
Each remaining layer tuple has squared mass at most
$2^{-n\sum_e E_e(W_e/n)}$ by Theorem~\ref{a1:rate} and
the upper estimate on $d_n$. There are polynomially many tuples.
The rank converse and then compactness and lower semicontinuity
as $\delta\downarrow0$ give the stated minimum. Rate zero is free.
If a helper is shared, let one edge supply just a Bell pair
between $A$ and that helper, the other a Bell pair from the helper
to $B$. Keep the intermediate vertex in fixed pure states. Both
edge rates are zero separately, but swapping at the common helper
gives one ebit.

For three independent copies of a binary pure link in series
with squared Schmidt law $P=(0.9,0.1)$, put
$g(r)=\max_{D(Q\Vert P)\le r} H(Q)$. A single link has rate
$g(r)$: its obstacle in Appendix~\ref{envproof} gives the
converse, and a type measurement with types converging to $Q$
gives rate $H(Q)$ and exponent $D(Q\Vert P)$ by multinomial
bounds. Thus the true rate is $g(r/3)$. The worst independently
optimized cut gives $g(r)$, since a cut crossing three edges can
discard two. There is a strict gap for
$0<r<D((1/2,1/2)\Vert P)$ by strict increase towards uniformity.

The mean comparison constrains any nearly optimal instrument.
Let $T$ be the flagged log rank of a SEP instrument whose expectation
is within $\delta$ of the optimal SEP mean. Write $S_T,S_L$ for
its survival function and that of the routed yield.
Theorem~\ref{a8:flow} gives $\int(S_T-S_L)_+=O(\log(n+1))$
by translating the argument and using the common $O(n)$ range.
Since $\int(S_L-S_T)\le\delta$, the integral of the absolute
difference is $O(\log(n+1))+\delta$. Thus for $\delta=o(\sqrt n)$
every such instrument has the same limiting fluctuations in law
by quantile coupling and Corollary~\ref{a8:mean}.

\subsection{Direct routing for independent hyperedges}

\begin{proposition}\label{a4:routing}
Suppose $x$ is a tensor product over a fixed finite hypergraph,
with edge states $\sum_i\sqrt{P_e(i)}|i\rangle^{\otimes |e|}$
on separate registers. Draw independent words $w_e\sim P_e^{\otimes n}$
and give edge $e$ capacity $I_e=-\log P_e^{\otimes n}(w_e)$.
Let $C$ be the minimum separating cut capacity, counting each split
edge once. For every $k>0$ some $c$ gives, uniformly in $M\ge1$
for all sufficiently large $n$, with $u=\log M$ and $N=n+1$,
\[
 \Pr(C\ge u+c\log N)-N^{-k}
 \le p_n(M)\le
 \Pr(C\ge u-c\log N)+N^{-k}.
\]
The lower bound uses only type measurements and integral routing.
This protocol attains the logarithmic accuracy of Theorem~\ref{a4:rank}.
\end{proposition}
\begin{proof}
There are at most $N^d$ joint types for fixed $d$. Measure one
register per edge for its type. Conditional on the tuple the states
are uniform GHZ states of type sizes $m_e$. Except on mass at most
$N^{-k}$ the tuple probability $\prod_e m_e2^{-I_e}$ is at least
$N^{-k-d}$. Thus replacing $I_e$ by $\lfloor\log m_e\rfloor$
loses at most $(k+d)\log N$ plus the edge count on any cut.
A uniform GHZ state of size $m$ reduces deterministically to size
$r\le m$ by measuring one register with effects the projections
onto all $r$-subsets divided by $\binom{m-1}{r-1}$ and relabeling
after announcing the subset. This yields the stated integer
capacities in GHZ bits.

Replace each hyperedge by one directed arc from entry to exit of
its integer capacity. Connect incident vertices to entry and exit
to incident vertices by arcs exceeding the total finite capacity.
For fixed vertex sides a split edge forces entry and exit to opposite
sides and an unsplit edge costs zero in a minimum extension.
Starting at zero flow, augment by integer bottlenecks on residual
paths until no path remains. The reachable set then gives a cut
with all outgoing arcs saturated and incoming flow zero, proving
optimality. Removing cycles and extracting unit paths realizes the
integer minimum cut. For each traversal, measuring unused incident
registers in the Hadamard basis and correcting the parity phase
leaves a Bell pair between the two path vertices. Entanglement
swapping along paths supplies $\lceil u\rceil$ pairs on the stated
good event for sufficiently large $c$. Reduce their rank to $M$.

Conversely expand the unmeasured input into orthogonal joint types.
For each tuple with $C<u-c\log N$, its component has rank below
$MN^{-c}$ on a minimizing cut since each split size is at most
$2^{I_e}$ and unsplit states factor across the cut. The sum of these
components maps under each product Kraus operator to rank at most
$MN^{d-c}$ even though the minimizing cuts may differ. The squared
residual equals the complementary probability. The rank argument
in Theorem~\ref{a4:moderate} bounds success by that probability
divided by $1-N^{d-c}$, giving the claimed error for $c>d+k+1$.

Finally each capacity may be replaced independently by its normal
with matching mean and variance at cost $O(\log N/\sqrt n)$ in
the survival probability. Conditional on the others the allowed
values form a ray, the whole line or the empty set. For a nonconstant
edge use the singleton smoothing and window argument of
Theorem~\ref{a4:chain} directly on the surprisal sum (realized on
a bipartite state with spectrum $P_e$); constants stay fixed.
On $x$ the centered cut surprisal is the sum of centered symbol
surprisals on split edges, one register per edge. Independence and
perfect agreement of symbols on an edge give precisely the covariance
matrix of the normalized Gaussian cut vector $(Z_S)_{S\in\mathcal L}$. Nonminimizing cuts have a linear mean
gap and exponentially small normal lower tails near $nH$. Applying
the same quantile argument as in Theorem~\ref{a4:rank} proves the
last claim, including deterministic coordinates.
\end{proof}

\section{Further consequences and finite checks}
\subsection{Deterministic fidelity and literal endpoint ranks}
For trace-preserving LOCC or SEP and $R\ge0$ let $f_n(M)$ denote the supremum
of the squared fidelity with the rank-$M$ target. Then
\[
 \lim_n -n^{-1}\log f_n(\lceil 2^{nR}\rceil)
 =\min_{0\le s\le D}\{E_x(s)+(R-s)_+\}.
\]
Indeed use exact success at rate $s$, reduce larger ranks or embed
smaller ranks and complete the failure output arbitrarily.
Conversely apply the layer decomposition of Theorem~\ref{a8:flow}
to one edge. For a layer $z$ of total separating rank $k$,
each product Kraus image has rank at most $k$. Cauchy--Schwarz
on singular values bounds its squared target overlap by
$\min(1,k/M)$ times its squared norm. Sum over the refined
branches by trace preservation. The triangle inequality for
the vector of branch amplitudes costs only a polynomial factor
over the layers. Using $k\le a(n)2^{ns}$ and
$\|z\|^2\le 2^{-nE_x(s)}$ gives the reverse bound, even for SEP.

The closed convention at the top rate is essential. For the
normalized three-dimensional alternating tensor with one helper,
each slice is skew symmetric. At odd $n$ every contraction is
skew symmetric of odd size, hence rank $3^n$ is impossible.
For two copies, contracting against the unnormalized diagonal
vector gives, up to a nonzero scalar,
$|\Omega\rangle\langle\Omega|-\mathrm{Swap}$,
$\Omega=\sum_{i=1}^3|ii\rangle$, by contracting the two
alternating symbols. This matrix is invertible. A filter and
repetition give at least exponentially small full-rank success
at every even length. Thus even existence of the literal full-rank
exponent can fail.

\subsection{The random output spectrum}
Contract each helper of $x^{\otimes n}$ by an independent Haar unit
vector, without Born reweighting of the directions, and normalize
the resulting matrix. Give each positive
squared Schmidt coefficient $\lambda_i$ probability $\lambda_i$.
Then almost surely the conditional law of
$(-\log\lambda_i-nH)/\sqrt n$ converges weakly to the law of $Y$,
and the entropy is $nH+\sqrt n\,\mathbb E Y+O(\log(n+1))$ almost
surely and in expectation.

To prove this, first factor out any pure block of helpers until
none remains. Its contraction is a nonzero scalar almost surely.
Each minimizing cut splits off zero entropy on such a block, so it
also contributes zero centered surprisal; each reduced minimizing
cut lifts by placing the entire block on one side. Use standard
Gaussian vectors instead of unit vectors, as radii cancel.
For the unnormalized matrix $X$ the squared tail $T_j$ beyond rank
$j$ and the squared norm have exponentially small variances uniformly
in $j$. Indeed, holding the other contractions fixed, let $F_i$
map helper $i$ into the vectorized output. Squared distance to the
rank-$j$ cone has real gradient in helper $i$ of norm at most
$2\|X\|_2\|F_i\|_{\rm op}$ almost everywhere, by the Lipschitz
property of distance. Gaussian Poincar\'e and Cauchy--Schwarz apply:
writing $q_S$ for the one-copy purity on the helpers in $S$ only,
\[
 \mathbb E\|X\|_2^4=\sum_S q_S^n,\quad
 \mathbb E\operatorname{tr}[(F_i^*F_i)^2]=\sum_{S\ni i}q_S^n .
\]
These are the two-copy Wick expansion with identity plus swap at
each contracted helper, and a compulsory swap at $i$ in the second
expression. All nonempty purities are below one. The expected squared
norm is one. On a polynomial-size grid, normalized tails therefore
differ from the unnormalized expectations by exponentially little
eventually almost surely by Chebyshev and Borel--Cantelli; the same
holds in mean by boundedness of normalized tails and the norm estimate.

The proof of Theorem~\ref{a1:block} bounds $\mathbb E T_j$ below
before terminal filtering, and success at rank $j$ bounds it above.
Thus Theorem~\ref{a4:rank} and its shifted Schur comparison squeeze
these expectations to $\Pr(Y>b)$ at $\log j=nH+b\sqrt n+o(\sqrt n)$
for $b\ne0$ in range. For the normalized tails $t_j$ and surprisal
$J$, $t_{\lceil2^u\rceil}\le\Pr(J>u)\le t_j+j2^{-u}$.
Use the integer log-rank grid with a $4\log(n+1)$ downward shift
on the right. Below zero the survival is one and above $nD$ it
is at most $2^{nD-u}$. A countable dense set of continuity points
suffices. For uniform integrability use the same upper and lower
bounds on $\mathbb E T_j$ with the single-edge layer tails from
Corollary~\ref{a8:mean}, taking the adjustable $N=(n+1)^4$
in \eqref{a4:direct}--\eqref{a4:converse} and in the pre-filter
estimate. Both outer tails within $[0,nD]$ at distance $z\sqrt n$
from $nH$, $z\ge1$, are bounded by $C e^{-cz^2}+O(n^{-3})$,
in expectation and eventually almost surely by the grid estimate.
Beyond $nD$ the integrated standardized tail is at most
$1/(\sqrt n\ln 2)$. This already gives the expansion with $o(\sqrt n)$ error.
For the stated precision compare directly with the single-edge
layer $W$ in Corollary~\ref{a8:mean}. On $0\le u\le nD$, the two
tail inequalities above with $j=\lfloor 2^u/(n+1)^4\rfloor$ on
the right, the pre-filter and converse estimates and grid
concentration squeeze the survival of $J$ between those of $W$
shifted by $O(\log(n+1))$ with additive error $O(n^{-3})$.
Use integer grid neighbors by monotonicity, the trivial upper
bound when $j=0$, and zero lower bound beyond the last layer.
The grid can include both rounded ranks for every integer $u$.
Hence the integrated absolute difference is $O(\log(n+1))$,
eventually almost surely and also for the expected survival.
The single-edge integral estimate in the corollary gives the claim.

\subsection{Finite-block checks}
For a binary link with spectrum $(3/4,1/4)$ Table~\ref{control}
compares two asymptotic predictions with the exact Vidal optimization.
Equal Schmidt probabilities can be grouped because the objective
is fractional linear within each type. For a type with $j$ occurrences of the smaller eigenvalue,
the multiplicity is $\binom nj$ and each weight is $3^{n-j}/4^n$.
We evaluate Vidal's formula at cumulative type boundaries using
rational arithmetic and search over integer log ranks. Only the displayed residuals use floating point.

\begin{table}[!ht]
\centering
\begin{tabular}{rrrr}
\toprule
$n$ & Whole ebits & Normal residual & Reliability residual\\
\midrule
32&24&0.65770&0.54345\\
64&48&$-0.21853$&0.37512\\
128&99&0.39361&0.50764\\
256&201&0.71933&0.39207\\
512&405&0.10002&0.29070\\
1024&816&0.06427&0.17911\\
\bottomrule
\end{tabular}
\caption{The largest whole-ebit yield at success $3/4$ and its
difference from the prediction in Theorem~\ref{bounded}. The last
column is $-\log(1-p_n(2^{5n/8}))-nL(5/8)-\tfrac12\log n$.
The whole-ebit normal residual cannot converge over all lengths,
since consecutive integer yields would then have differences
tending to the noninteger entropy. The table samples a subsequence.}\label{control}
\end{table}

As a separate check, we enumerated all sign outcomes for twelve seeded
four-slice inputs and checked the one-step bounds at 24 thresholds.
These checks test the finite inequalities used in the proof.

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{AI assistance.}\quad
The authors used AI tools including ChatGPT
for exploratory discussions, mathematical reasoning and proof
development, literature searches, computational checks, and the
preparation and revision of the manuscript.

\end{minipage}

\end{document}